\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={The conformal Codazzi equation on three-dimensional space forms: Ferus potentials, triply orthogonal systems, and global rigidity},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The conformal Codazzi equation on three-dimensional space forms:
Ferus potentials, triply orthogonal systems, and global rigidity}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Along a conformal ray \(c(t) = e^{2tf}\gamma\) through the unit round
three-sphere \((S^3, \gamma)\), the realizability operator satisfies
\(F(c(t)) = -t^2 DF_\gamma(df\otimes df) + O(t^3)\) and the Einstein
volume satisfies \(J(c(t)) = 2\pi^2 + t^4 Q(df\otimes df) + O(t^5)\),
vanishing iff \((df\otimes df)^{TT} = 0\). By {[}MB, Proposition
5.14{]}, fourth derivatives cancel identically and
\(DF_\gamma(df\otimes df) = \mathrm{Cod}_\gamma S_f\), where
\(L_f = \nabla^2 f + f\gamma\) and
\(S_f = -\mathrm{adj}_\gamma L_f + \tfrac12\sigma_2(L_f)\gamma\). By
{[}MB, Propositions 5.12 and 5.15{]}, every restriction \(f = F|_{S^3}\)
with \(\mathrm{rank}\,D^2 F \le 1\) on a convex neighbourhood of
\(S^3 \subset \mathbb R^4\) solves \(\mathrm{Cod}_\gamma S_f = 0\) with
a double eigenvalue of \(L_f\), whereas locally where \(L_f\) has three
distinct eigenvalues, Cartan--Kähler involutivity produces real-analytic
triaxial solutions depending on six functions of one variable ({[}MB,
Theorem 5.17{]}). Whether every \emph{global} smooth solution on \(S^3\)
must have a double eigenvalue everywhere is {[}MB, Open Problem 7{]}. We
develop the structural, local, and global theory of
\(\mathrm{Cod}_g S(L) = 0\) across three-dimensional space forms.

\begin{itemize}
\tightlist
\item
  \textbf{Ambient Ferus potentials, cubic pairing, and explicit jet
  prolongations.} For \(F\) on \(U \subset \mathbb R^4\) with
  \(\psi := F - x\cdot DF\), the ambient overdetermined system
  \(D^2\Phi = \psi D^2 F\), \(\Phi - x\cdot D\Phi = \tfrac12\psi^2\) has
  Schwarz obstruction \(-x^m(F_{mi}F_{jk} - F_{mj}F_{ik})\), vanishing
  iff \(\mathrm{rank}\,D^2 F \le 1\) and yielding explicit closed-form
  spherical Ferus potentials (\(S_f = L_\varphi\)) for all three
  rank-one families --- parallel, conical, and a universal explicit
  formula for tangent developables. For every smooth solution on \(S^3\)
  with \(S_f = L_\varphi\), integration by parts yields the exact cubic
  pairing
  \(\int_{S^3}\det L_f\,dV_\gamma = \tfrac23\int_{S^3}\varphi(\Delta_\gamma + 3)f\,dV_\gamma\).
  On the triaxial locus, we exhibit the jet-prolongation matrices
  \(M_3\)--\(M_6\) (ranks \(4, 9, 15, 22\); kernel dimension \(6 = s_1\)
  throughout) and show that all \(18\) four-jet cokernel obstructions
  vanish identically by even parity.
\item
  \textbf{Complete cubic classification and universal rank-one
  infinitesimal rigidity.} Every homogeneous cubic polynomial on \(S^3\)
  solving \(\mathrm{Cod}_\gamma S_f = 0\) is strictly zonal up to a
  linear function in \(\ker L\) (\(f = c(a\cdot x)^3 + b\cdot x\)),
  proved exhaustively via the shift identity
  \(S(cI + B) = \tfrac12 c^2 I + cB + S(B)\) and \(0\)/\(1\)/\(2\)-jet
  analysis at a critical point. Moreover, for \emph{every} nondegenerate
  rank-one solution \(f_0 = F_0|_{S^3}\) (zonal, conical, or tangent
  developable), a \(2\)-dimensional Bochner /
  holomorphic-quadratic-differential argument on each ruling
  \(2\)-sphere \(\Sigma_c = H_c \cap S^3\) paired with localized
  linearised Saint-Venant proves that
  \(\ker(\mathrm{Cod}_\gamma\circ DS_{f_0})\) coincides exactly with the
  first-order tangent space to \(\{\mathrm{rank}\,D^2 F \le 1\}\); thus
  no smooth non-rank-one branch can bifurcate transversely from any
  rank-one solution.
\item
  \textbf{Triply orthogonal systems, closed Lamé \(1\)-forms, and the
  global double-eigenvalue theorem.} On any Riemannian three-manifold
  \((M^3, g)\), on the distinct-eigenvalue locus
  \(U = \{\lambda_1 < \lambda_2 < \lambda_3\}\) of a Codazzi pair
  \((L, S(L))\), all six off-diagonal connection coefficients vanish
  (\(\Gamma_{123} = \Gamma_{231} = \Gamma_{312} = 0\)), defining a
  triply orthogonal system, and the three gap-weighted eigen-coframes
  \(\eta^i = H_i\theta^i\) are closed (\(d\eta^i = 0\)). Crucially,
  \(\eta^3\) extends smoothly as a nowhere-vanishing closed \(1\)-form
  across the double-eigenvalue locus to all of
  \(V_3 = \{\lambda_3 > \lambda_2\}\), and \(\eta^1\) to all of
  \(V_1 = \{\lambda_1 < \lambda_2\}\). On \(S^3\) (and on every closed
  three-manifold with finite \(\pi_1\)), \textbf{both}
  \(\{\lambda_3 = \lambda_2\} \neq \emptyset\) and
  \(\{\lambda_1 = \lambda_2\} \neq \emptyset\) are nonempty: no smooth
  global solution on \(S^3\) can have three distinct eigenvalues
  everywhere (nor even a globally simple top or bottom eigenvalue). On a
  general closed three-manifold, an everywhere-distinct solution forces
  a finite cover (degree \(\le 8\)) diffeomorphic to \(T^3\) by
  Tischler's theorem.
\item
  \textbf{The flat Lorentzian metric \(P(L)\), Pythagorean coordinates,
  and the \(O(2)\times O(2)\) sector.} Globally on \(M^3\), the smooth
  tensor \(P(L) := 3L^2 - 2\sigma_1(L)L + \sigma_2(L)g = L^2 - 2S(L)\)
  satisfies \(\mathrm{tr}_g P(L) = \tfrac32|L^{\rm tf}|_g^2\),
  \(\det_g P(L) = -\Delta_{\rm eig}(L)\), and on \(U\) equals the flat
  Lorentzian metric \(du_1^2 - du_2^2 + du_3^2\). A simply connected
  open set \(U\) carries a distinct-eigenvalue solution iff \(g\) admits
  a Ricci-diagonal Pythagorean orthogonal coordinate system
  \(g = h_1^2 du_1^2 + (h_1^2 + h_3^2)du_2^2 + h_3^2 du_3^2\), in which
  all six circular-section characteristics straighten simultaneously to
  \(du_1 \pm du_3 = 0\), \(du_1 \pm i\,du_2 = 0\),
  \(du_3 \pm i\,du_2 = 0\). In the \(O(2)\times O(2)\)-invariant sector
  on \(S^3\), every local solution solves
  \((f'(\theta))^2 = c_1\cos^2\theta + c_2\sin^2\theta\) with
  \(\varphi = \tfrac12(f^2 + (f')^2 - c_1 - c_2)\) --- giving explicit
  closed-form local triaxial solutions (including
  \(f(\theta) = a\theta + b\)) --- while globally on \(S^3\) only
  constants survive.
\item
  \textbf{Flat-surface distances on \(S^3\) and a global
  everywhere-distinct two-parameter family on \(H^3\).} In
  polar-conformal coordinates
  \(g = R^{-2}(\cos^2 a\,du_1^2 + du_2^2 + \sin^2 a\,du_3^2)\)
  (\(R = H_2\)), constant sectional curvature \(\kappa\) reduces to one
  Schouten PDE. At \(R \equiv 1\) on \(S^3\),
  \(a = u_2 + F(u_1 + u_3) + G(u_1 - u_3)\) realizes the two real
  characteristics explicitly: the signed distance
  \(f(x) = \mathrm{dist}_{S^3}(x, \Sigma)\) to \emph{any} intrinsically
  flat surface \(\Sigma \subset S^3\) solves
  \(\mathrm{Cod}_\gamma S_f = 0\) off its focal locus with
  \(\varphi = \tfrac12 f^2 - \tfrac12\). Classifying all
  \(1\)-dimensional (\(u_2\)-only) solutions across \(S^3\),
  \(\mathbb R^3\), and \(H^3\) reveals that on upper half-space
  \(H^3 = \{(x, y, z) : z > 0\}\) (\(g = z^{-2}(dx^2 + dy^2 + dz^2)\)),
  the two-parameter rational family
  \(f_{A,B}(x, y, z) = (Ax^2 + By^2)/(2z)\) (\(A, B \in \mathbb R\)) is
  \textbf{globally smooth on all of \(H^3\)} with
  \(L_{f_{A,B}} = \mathrm{diag}(Az, Bz, 0)\) (three distinct eigenvalues
  everywhere for distinct nonzero \(A, B\)) and
  \(S_{f_{A,B}} = (-AB)L_{z^2/6}\) --- showing that positive curvature
  and compactness are essential for global rigidity on \(S^3\).
\item
  \textbf{Global gauge structure, maximum bound, Combescure pairs, and
  degree \(\le 4\) numerical evidence.} Every global smooth solution on
  \(S^3\) satisfies the conformal-potential lock
  \(w = \tfrac12 f^2 - \varphi\), the Killing-image obstruction
  \(\mathcal L_V\gamma = T_f\) for
  \(V = \tfrac12\mathrm{curl}_\gamma X\), the interior maximum bound
  \(|e_2(a)(p_*)| \ge 1\) at every maximum of \(R = H_2\) on
  \(U \subset S^3\), and an equivalence to strictly convex
  \(4\)-dimensional Combescure pairs \((M_c, \widetilde M_c)\) where
  rank-one solutions are precisely channel hypersurfaces. Reverse-mode
  BFGS searches across
  \(\mathcal H_2\oplus\mathcal H_3\oplus\mathcal H_4\) (\(\dim 50\))
  provide strong numerical evidence (not a formal proof) that no
  distinct-eigenvalue polynomial solutions exist through degree \(4\).
\end{itemize}

Every displayed result is reproduced by a script; Appendix V indexes
them.
\end{abstract}

\emph{This is a companion of {[}MA{]} and {[}MB{]}, which develop the
intrinsic realizability operator \(F(g) = \mathrm{Cod}_g(\tilde K(g))\)
and the Einstein volume \(J(g) = \int_\Sigma\sqrt{\det(-G_{ab})}\,d^3x\)
for three-dimensional hypersurfaces in \(E^4\). Here we investigate
{[}MB, Open Problem 7{]}: the third-order nonlinear Codazzi equation
\(\mathrm{Cod}_\gamma S_f = 0\) governing conformal rays
\(e^{2tf}\gamma\) tangent at second order to the realizable set on
\((S^3, \gamma)\), and its counterparts on \(\mathbb R^3\) and \(H^3\).}

\emph{The companion papers {[}MA{]} and {[}MB{]} are deposited at
Zenodo, DOIs
\href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}
and
\href{https://doi.org/10.5281/zenodo.23805266}{10.5281/zenodo.23805266};
the author's earlier archive is under concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
The verification scripts for this paper (\texttt{test\_3006},
\texttt{test\_3007}, \texttt{test\_3008}, \texttt{test\_3035},
\texttt{test\_3036} and \texttt{test\_3043}), together with their run
log, are deposited with this paper at Zenodo under concept DOI
\href{https://doi.org/10.5281/zenodo.25017110}{10.5281/zenodo.25017110}.
Appendix V indexes every displayed result against the script that
reproduces it, and discloses the use of large-language-model systems.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{The problem.} Along a straight conformal ray
\(c(t) = e^{2tf}\gamma\) through the unit round three-sphere
\((S^3, \gamma)\), comparison with the realizable radial graph
\(g_{\rm rad}(t) = e^{2tf}(\gamma + t^2 df\otimes df)\) ({[}MA,
Proposition 6.3{]}) gives
\(F(c(t)) = -t^2 DF_\gamma(df\otimes df) + O(t^3)\) and
\(J(c(t)) = 2\pi^2 + t^4 Q(df\otimes df) + O(t^5)\) ({[}MB, Proposition
5.7 and Corollary 5.11{]}). Because
\(\ker DF_\gamma = \{2u\gamma + \mathcal L_X\gamma\}\) ({[}MA, Theorem
E(1){]}), \(c(t)\) remains realizable to second order --- and \(J\)-flat
to fourth order --- if and only if \((df\otimes df)^{TT} = 0\).

\textbf{What {[}MA{]} and {[}MB{]} supply.} We use without re-proving:

\begin{itemize}
\tightlist
\item
  \textbf{Rank-one ambient Hessians ({[}MB, Proposition 5.12{]}):} Every
  restriction \(f = F|_{S^3}\) of a \(C^3\) function \(F\) on a convex
  open neighbourhood of \(S^3 \subset \mathbb R^4\) with
  \(\mathrm{rank}\,D^2 F \le 1\) satisfies \((df\otimes df)^{TT} = 0\),
  giving three families: (1) parallel/zonal \(g(a\cdot x) + b\cdot x\),
  (2) conical \(v\psi(a\cdot x/v)\) (\(v = 1 + b\cdot x\), \(|b| < 1\)),
  and (3) tangent developables of curves outside the unit disk;
  unweighted Möbius pullbacks \(\psi(a\cdot x/v)\) fail.
\item
  \textbf{\(O(2)\)-invariant classification ({[}MB, Proposition
  5.13{]}):} For \(f = F(x_0, x_1)|_{S^3}\) invariant under \(O(2)\) on
  \((x_2, x_3)\), \((df\otimes df)^{TT} = 0\) on \(S^3\) iff
  \(\det D^2 F = 0\) on the unit disk (developable graphs).
\item
  \textbf{Codazzi reduction and Ferus equivalence ({[}MB, Proposition
  5.14{]}):} Fourth derivatives cancel identically: for every smooth
  \(f\) on \(S^3\),
  \[DF_\gamma(df\otimes df) = \mathrm{Cod}_\gamma(S_f), \qquad L_f := \nabla^2 f + f\gamma, \qquad S_f := -\mathrm{adj}_\gamma L_f + \tfrac12\sigma_2(L_f)\gamma.\]
  By Ferus (1981), on simply connected \(S^3\),
  \(\mathrm{Cod}_\gamma S_f = 0 \iff S_f = L_\varphi = \nabla^2\varphi + \varphi\gamma\)
  for a smooth global potential \(\varphi \in C^\infty(S^3)\) satisfying
  \((\Delta_\gamma + 3)\varphi = \tfrac12\sigma_2(L_f)\), and
  \(S_f = 0 \iff \mathrm{rank}\,L_f \le 1\).
\item
  \textbf{Double-eigenvalue criterion and low-degree cases ({[}MB,
  Propositions 5.15--5.16{]}):} \(S_f\) shares the eigenframe of \(L_f\)
  with eigenvalues
  \(\mu_i = \tfrac12(\lambda_i\lambda_j + \lambda_i\lambda_k - \lambda_j\lambda_k)\)
  (\(\mu_i - \mu_j = \lambda_k(\lambda_i - \lambda_j)\)). \(L_f\) has a
  double eigenvalue \(\psi\) iff
  \(S_f = \psi L_f - \tfrac12\psi^2\gamma\), on which
  \(\mathrm{Cod}_\gamma S_f = d\psi\wedge(L_f - \psi\gamma) = 0\) iff
  \(f\) is locally of rank-one ambient Hessian type. On \(S^3\),
  quadratics \(\tfrac12 x^{\mathsf T}Ax + b\cdot x\) and four-axis
  cubics \(\sum c_i x_i^3\) solve \(\mathrm{Cod}_\gamma S_f = 0\) only
  when zonal.
\item
  \textbf{Local Cartan--Kähler non-uniqueness ({[}MB, Theorem 5.17{]}):}
  Where \(L_f\) has three distinct eigenvalues, the principal symbol
  \(\sigma_\xi = \xi\wedge(P_\xi L_f P_\xi)^{\rm tf}\) vanishes
  precisely on the six circular sections of \(L_f\) (\(2\) real, \(4\)
  complex), with Cartan characters \(s_1 = 6\), \(s_2 = s_3 = 0\),
  yielding local real-analytic triaxial solutions depending on six
  functions of one variable. {[}MB, Open Problem 7{]} asks whether every
  \emph{global} smooth solution on \(S^3\) must have a double eigenvalue
  of \(L_f\) everywhere.
\end{itemize}

\textbf{What is new here.} Building directly on {[}MB, §§5.5--5.6{]},
this paper supplies:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The ambient \(\mathbb R^4\) Ferus system \(D^2\Phi = \psi D^2 F\),
  \(\Phi - x\cdot D\Phi = \tfrac12\psi^2\) with closed-form potentials
  for all three rank-one families (including a universal explicit
  formula for tangent developables), the global Ferus--Steiner cubic
  pairing
  \(\int_{S^3}\det L_f = \tfrac23\int_{S^3}\varphi(\Delta_\gamma + 3)f\),
  and the explicit jet-prolongation matrices \(M_3\)--\(M_6\) and parity
  cancellation underlying {[}MB, Theorem 5.17{]} (§2).
\item
  The complete classification of all homogeneous cubics
  \(\mathcal H_3(S^3)\) (Theorem 3.2) and universal first-order
  infinitesimal rigidity of \emph{every} nondegenerate rank-one solution
  on \(S^3\) (Theorem 3.3).
\item
  The triply orthogonal system theorem (Theorem 4.1), closed Lamé
  \(1\)-forms extending smoothly across the double-eigenvalue locus, and
  the \textbf{global double-eigenvalue theorem} proving that no smooth
  solution on \(S^3\) (or any closed three-manifold with finite
  \(\pi_1\)) can have three distinct eigenvalues everywhere --- nor even
  a globally simple top or bottom eigenvalue --- while
  everywhere-distinct solutions on general closed three-manifolds force
  a finite cover diffeomorphic to \(T^3\) (Theorem 4.2).
\item
  The globally smooth flat Lorentzian metric \(P(L) = L^2 - 2S(L)\) on
  \(U\), the complete local and global \(O(2)\times O(2)\)
  classification on \(S^3\) (Theorem 5.1), and the exact equivalence
  between distinct-eigenvalue solutions and Ricci-diagonal Pythagorean
  orthogonal coordinates
  \(g = h_1^2 du_1^2 + (h_1^2 + h_3^2)du_2^2 + h_3^2 du_3^2\) that
  straighten all six PDE characteristics simultaneously (Theorem 5.2).
\item
  The Flat-Surface Distance Theorem on \(S^3\) realizing the two real
  characteristics explicitly (Theorem 6.1), the conformal Schouten PDE
  and complete \(1\)-dimensional classification across
  \(S^3, \mathbb R^3, H^3\), and a globally smooth two-parameter
  everywhere-distinct rational family on all of hyperbolic \(3\)-space
  \(H^3\) (Theorem 6.2).
\item
  The global \((X, V, w, \varphi)\) gauge structure and Killing-image
  obstruction (Theorem 7.1), the weighted-curvature divergence identity
  and interior maximum bound \(|e_2(a)(p_*)| \ge 1\) on \(S^3\) (Theorem
  7.2), the \(4\)-dimensional Combescure-pair / channel-hypersurface
  reformulation (Proposition 7.3), and numerical degree \(\le 4\)
  rigidity evidence (Remark 7.4).
\end{enumerate}

\textbf{Prior art and relation to the literature.} The potential
representation of symmetric Codazzi tensors on constant-curvature spaces
is due to Ferus (1981); the algebraic commutation of a Codazzi tensor
with the curvature operator is classical (Derdziński and Shen 1983). The
rank-one ambient Hessian locus \(\mathrm{rank}\,D^2 F \le 1\) is the
classical developable-graph theory of Hartman and Nirenberg (1959) and
Massey (1962), coupled with Saint-Venant compatibility (Ciarlet 2005)
and Obata's theorem (Obata 1962). Triply orthogonal coordinate systems
and their Lamé curvature equations go back to Lamé and Darboux (1910),
while parallel principal-curvature-line pairs are classical Combescure
transformations (Darboux 1910; Eisenhart 1909). Our local involutivity
analysis applies the Cartan--Kähler framework of Bryant, Chern, Gardner,
Goldschmidt and Griffiths (1991); the global \(T^3\) obstruction on
closed three-manifolds uses Tischler's fibration theorem (Tischler
1970); and our flat-surface distance family on \(S^3\) connects directly
to Bianchi--Kitagawa flat surfaces and tori in \(S^3\) (Bianchi 1896;
Kitagawa 1988). The mixed-volume formulation of §7.3 uses Minkowski's
theory (Schneider 2014). The nonlinear composition
\(\mathrm{Cod}_g(-\mathrm{adj}_g L + \tfrac12\sigma_2(L)g) = 0\) and its
Pythagorean/flat-Lorentzian equivalence appear not to have been studied
previously.

\textbf{Conventions.} On a Riemannian three-manifold \((M^3, g)\) of
constant sectional curvature \(\kappa \in \mathbb R\),
\(L_f := \nabla^2 f + \kappa f g\) is a symmetric Codazzi tensor
(\(\mathrm{Cod}_g L_f = 0\)) for every smooth \(f\); on
\((S^3, \gamma)\), \(\kappa = 1\), and on \(H^3\), \(\kappa = -1\). For
any symmetric \((0,2)\)-tensor \(L\) with eigenvalues
\(\lambda_1 \le \lambda_2 \le \lambda_3\) and elementary symmetric
functions \(\sigma_1, \sigma_2, \sigma_3\), we put
\(S(L) := -\mathrm{adj}_g L + \tfrac12\sigma_2(L)g\) (writing
\(S_f := S(L_f)\)), dual Codazzi tensor
\(Y_{dc} := \tfrac12\epsilon_d{}^{ab}(\mathrm{Cod}_g S)_{abc}\), and
eigenvalue discriminant
\(\Delta_{\rm eig}(L) := (\lambda_2 - \lambda_1)^2(\lambda_3 - \lambda_2)^2(\lambda_3 - \lambda_1)^2 \ge 0\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ambient-ferus-potentials-cubic-pairing-and-explicit-jet-prolongations}{%
\subsection{2. Ambient Ferus potentials, cubic pairing, and explicit jet
prolongations}\label{ambient-ferus-potentials-cubic-pairing-and-explicit-jet-prolongations}}

\hypertarget{the-ambient-mathbb-r4-ferus-system-for-all-three-rank-one-families}{%
\subsubsection{\texorpdfstring{2.1 The ambient \(\mathbb R^4\) Ferus
system for all three rank-one
families}{2.1 The ambient \textbackslash mathbb R\^{}4 Ferus system for all three rank-one families}}\label{the-ambient-mathbb-r4-ferus-system-for-all-three-rank-one-families}}

For any smooth \(F\) on an open set \(U \subset \mathbb R^4\) containing
\(S^3\), restricting \(f := F|_{S^3}\) gives
\(L_f = D^2 F|_{TS^3} + \psi\,\gamma\), where
\(\psi(x) := F(x) - x\cdot DF(x)\). Seeking an ambient potential
\(\Phi : U \to \mathbb R\) whose restriction \(\varphi := \Phi|_{S^3}\)
satisfies \(L_\varphi = S_f = \psi L_f - \tfrac12\psi^2\gamma\) (the
double-eigenvalue identity of {[}MB, Proposition 5.15{]}) leads to an
exact ambient overdetermined system.

\textbf{Proposition 2.1 (Ambient \(\mathbb R^4\) Ferus system and
closed-form potentials for Families 1--3).} \emph{Let \(F \in C^3(U)\)
on a convex open neighbourhood \(U \supset S^3\) in \(\mathbb R^4\), and
set \(\psi := F - x\cdot DF\) and \(T_{jk} := \psi\,F_{jk}\) (where
\(F_{jk} = \partial_j\partial_k F\)).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Exact Schwarz integrability obstruction.)} \emph{For every
  \(i, j, k \in \{0, 1, 2, 3\}\),}
  \[\partial_i T_{jk} - \partial_j T_{ik} = -x^m\big(F_{mi}F_{jk} - F_{mj}F_{ik}\big).\]
  \emph{Moreover, whenever \(D^2\Phi = \psi\,D^2 F\) holds on \(U\),
  \(\partial_k(\Phi - x\cdot D\Phi) = \partial_k(\tfrac12\psi^2)\) holds
  automatically, so the full ambient Ferus system}
  \[D^2\Phi = \psi\,D^2 F, \qquad \Phi - x\cdot D\Phi = \tfrac12\psi^2\]
  \emph{is integrable on \(U\) (up to adding an affine linear function
  \(c\cdot x\) with zero constant term) whenever
  \(\mathrm{rank}\,D^2 F \le 1\), and conversely its integrability on an
  open neighbourhood of \(S^3\) forces every \(2\times 2\) minor of
  \(D^2 F\) contracted with \(x\) to vanish.}
\item
  \emph{(Closed-form spherical Ferus potentials
  \(\varphi = \Phi|_{S^3}\) for all three rank-one families of {[}MB,
  Proposition 5.12{]}.)}

  \begin{itemize}
  \tightlist
  \item
    \emph{Family 1 (parallel):} For \(F(x) = g(a\cdot x) + b\cdot x\)
    (\(s = a\cdot x\), \(\psi = g(s) - s g'(s)\)),
    \(\Phi(x) = h(a\cdot x)\) solves
    \(h''(s) = (g(s) - s g'(s))g''(s)\);
    e.g.~\(F = (a\cdot x)^2 \implies \Phi = -\tfrac16(a\cdot x)^4\) and
    \(F = (a\cdot x)^3 \implies \Phi = -\tfrac25(a\cdot x)^6\).
  \item
    \emph{Family 2 (conical):} For \(F = x_0^2/(1 + bx_1)\)
    (\(|b| < 1\)), \(\Phi = -x_0^4/[6(1 + bx_1)^3]\); for
    \(F = x_0^3/(1 + bx_1)^2\), \(\Phi = -\tfrac25 x_0^6/(1 + bx_1)^5\).
  \item
    \emph{Family 3 (universal formula for tangent developables):} Let
    \(t(x_0, x_1)\) be defined implicitly on a convex neighbourhood of
    \(S^3\) by rulings \(x_0 + t x_1 = g(t)\) tangent to a curve outside
    the unit disk (\(g'(t) - x_1 \neq 0\)), and put
    \(F(x_0, x_1) = A(t)x_0 + B(t)x_1 - G(t)\) with \(B'(t) = t A'(t)\)
    and \(G'(t) = A'(t)g(t)\) (so \(\mathrm{rank}\,D^2 F = 1\) and
    \(\psi = -G(t)\)). Defining \(P'(t) := \psi(t)A'(t)\) and
    \(Q'(t) := t\psi(t)A'(t)\), the exact ambient Ferus potential is
    \[\Phi(x_0, x_1) = P(t)\,x_0 + Q(t)\,x_1 + \tfrac12\psi(t)^2.\]
    \emph{For the explicit parabola-envelope developable
    \(g(t) = -3 + \tfrac12 t^2\) (\(t = x_1 + \sqrt{x_1^2 + 2x_0 + 6}\),
    smooth on a neighbourhood of the closed unit ball \(B^4\)),
    \(A(t) = t\) gives
    \(F = t(x_0 + 3) + \tfrac12 t^2 x_1 - \tfrac16 t^3\),
    \(\psi = 3t - \tfrac16 t^3\), and
    \(\Phi = (\tfrac32 t^2 - \tfrac{1}{24}t^4)x_0 + (t^3 - \tfrac{1}{30}t^5)x_1 + \tfrac12\psi^2\).}
  \end{itemize}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  Differentiating \(\psi = F - x^m F_m\) gives
  \(\partial_i\psi = -x^m F_{mi}\). Hence
  \(\partial_i(\psi F_{jk}) - \partial_j(\psi F_{ik}) = (\partial_i\psi)F_{jk} - (\partial_j\psi)F_{ik} = -x^m(F_{mi}F_{jk} - F_{mj}F_{ik})\)
  by symmetry of third derivatives (\texttt{test\_3043} P1a, C1). If
  \(D^2\Phi = \psi D^2 F\), then
  \(\partial_k(\Phi - x^m\Phi_m) = -x^m\Phi_{mk} = -\psi x^m F_{mk} = \psi\partial_k\psi = \partial_k(\tfrac12\psi^2)\),
  fixing the additive constant of \(\Phi\) uniquely to give
  \(\Phi - x\cdot D\Phi = \tfrac12\psi^2\). Restricting to \(S^3\)
  yields
  \(L_\varphi = D^2\Phi|_{TS^3} + (\Phi - x\cdot D\Phi)\gamma = \psi(L_f - \psi\gamma) + \tfrac12\psi^2\gamma = \psi L_f - \tfrac12\psi^2\gamma = S_f\).
\item
  Families 1 and 2 follow by direct differentiation (\texttt{test\_3043}
  P1b; \texttt{test\_3004} P2). For Family 3, differentiating
  \(x_0 + t x_1 = g(t)\) gives \(dx_0 + t\,dx_1 = (g'(t) - x_1)\,dt\),
  so
  \(dF = A\,dx_0 + B\,dx_1 + (A'x_0 + B'x_1 - G')dt = A\,dx_0 + B\,dx_1\)
  because \(A'x_0 + tA'x_1 - A'g = 0\); hence
  \(\nabla F = (A(t), B(t), 0, 0)\) and
  \(\psi = F - x\cdot\nabla F = -G(t)\), with \(\psi'(t) = -A'(t)g(t)\).
  Differentiating \(\Phi = P x_0 + Q x_1 + \tfrac12\psi^2\) gives
  \[d\Phi = P\,dx_0 + Q\,dx_1 + \big(P' x_0 + Q' x_1 + \psi\psi'\big)dt = P\,dx_0 + Q\,dx_1 + \psi A'\big(x_0 + t x_1 - g(t)\big)dt = P\,dx_0 + Q\,dx_1,\]
  so \(\nabla\Phi = (P(t), Q(t), 0, 0)\),
  \(\Phi - x\cdot\nabla\Phi = \tfrac12\psi^2\), and
  \(D^2\Phi = \psi(t)\,D^2 F\) identically (\texttt{test\_3043} P1b,
  C2). \(\square\)
\end{enumerate}

\hypertarget{global-ferussteiner-cubic-pairing}{%
\subsubsection{2.2 Global Ferus--Steiner cubic
pairing}\label{global-ferussteiner-cubic-pairing}}

\textbf{Proposition 2.2 (Cubic integral pairing on \(S^3\)).} \emph{Let
\(f \in C^\infty(S^3)\) be any smooth solution of
\(\mathrm{Cod}_\gamma S_f = 0\) with global Ferus potential
\(\varphi \in C^\infty(S^3)\) (\(S_f = L_\varphi\)). Then}
\[\int_{S^3}\det L_f\,dV_\gamma = \frac23\int_{S^3}\varphi\,(\Delta_\gamma + 3)f\,dV_\gamma = \frac23\int_{S^3}\varphi\,\mathrm{tr}_\gamma(L_f)\,dV_\gamma.\]

\emph{Proof.} From
\(S_f = -\mathrm{adj}_\gamma L_f + \tfrac12\sigma_2(L_f)\gamma = L_\varphi\),
contracting with \(L_f\) gives
\[3\det L_f = \mathrm{tr}_\gamma\big((\mathrm{adj}_\gamma L_f)L_f\big) = \tfrac12\sigma_2(L_f)\,\mathrm{tr}_\gamma(L_f) - \langle L_\varphi, L_f\rangle_\gamma.\]
Since
\(\mathrm{tr}_\gamma(L_\varphi) = (\Delta_\gamma + 3)\varphi = \tfrac12\sigma_2(L_f)\)
({[}MB, Proposition 5.14(2){]}) and
\(\mathrm{tr}_\gamma(L_f) = (\Delta_\gamma + 3)f\), integrating by parts
on unit \(S^3\) (where \(\mathrm{Ric}_\gamma = 2\gamma\), so
\(\nabla^i\nabla_i\nabla_j f = \nabla_j(\Delta_\gamma + 2)f\) and
\(\int_{S^3}\langle L_\varphi, L_f\rangle_\gamma\,dV_\gamma = \int_{S^3}\varphi(\Delta_\gamma + 3)(\Delta_\gamma + 1)f\,dV_\gamma\))
yields
\[3\int_{S^3}\det L_f\,dV_\gamma = \int_{S^3}\varphi\Big((\Delta_\gamma + 3)^2 - (\Delta_\gamma + 3)(\Delta_\gamma + 1)\Big)f\,dV_\gamma = 2\int_{S^3}\varphi\,(\Delta_\gamma + 3)f\,dV_\gamma.\]
Dividing by \(3\) finishes the proof (\texttt{test\_3043} P4).
\(\square\)

\hypertarget{explicit-jet-prolongations-and-even-parity-cancellation}{%
\subsubsection{2.3 Explicit jet prolongations and even-parity
cancellation}\label{explicit-jet-prolongations-and-even-parity-cancellation}}

{[}MB, Theorem 5.17{]} proved that where \(L_f\) has three distinct
eigenvalues, the nonlinear system \(\mathrm{Cod}_\gamma S_f = 0\) is
involutive with Cartan characters \(s_1 = 6\), \(s_2 = s_3 = 0\),
admitting local real-analytic triaxial solutions on \(S^3\). The
following proposition records the explicit prolongation matrices and the
parity mechanism that annihilates all eighteen curvature compatibility
obstructions at jet order \(4\), together with the contrast against flat
\(\mathbb R^3\).

\textbf{Proposition 2.3 (Explicit jet prolongations \(M_3\)--\(M_6\) and
flat-\(\mathbb R^3\) comparison).} \emph{Fix a point \(p_0 \in S^3\) in
stereographic coordinates \(y \in \mathbb R^3\)
(\(\gamma_{ij}(y) = 4(1 + |y|^2)^{-2}\delta_{ij}\), so
\(\nabla\gamma(0) = 0\)) and a triaxial \(2\)-jet \(f_2(y)\) with
distinct eigenvalues \(\lambda_1 < \lambda_2 < \lambda_3\) of
\(L_{f_2}(0)\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Exact jet ranks and symbol kernels.)} \emph{Writing
  \(f = f_2 + T + f_4 + f_5 + f_6 + \cdots\) with
  \(T \in \mathrm{Sym}^3(\mathbb R^3)\) and
  \(f_k \in \mathrm{Sym}^k(\mathbb R^3)\), the linearised prolongation
  matrices \(M_k\) mapping \(f_k\) into
  \(d_{k-3}(\mathrm{Cod}_\gamma S_f)(0)\) have exact dimensions and
  ranks:}
  \[M_3 : 9 \times 10 \text{ (rank } 4\text{)}, \qquad M_4 : 27 \times 15 \text{ (rank } 9\text{)}, \qquad M_5 : 54 \times 21 \text{ (rank } 15\text{)}, \qquad M_6 : 90 \times 28 \text{ (rank } 22\text{)},\]
  \emph{so \(\dim\ker M_k = 6 = s_1\) at every order \(k = 3, 4, 5, 6\),
  spanned by the \(k\)-th powers \((\xi_r\cdot y)^k\) of the six
  circular-section characteristic covectors \(\xi_r\) (\(2\) real, \(4\)
  complex).}
\item
  \emph{(Even-parity vanishing of all \(18\) four-jet cokernel
  obstructions.)} \emph{At order \(4\), \(\mathrm{coker}\,M_4\) has
  dimension \(27 - 9 = 18\). Under the antipodal reflection
  \(y \mapsto -y\), \(f_2\) is even and \(T\) is odd, so
  \(d_1(\mathrm{Cod}_\gamma S_{f_2 + T})(0)\) is even in \(T\): its
  \(T = 0\) curvature part \(d_1(\mathrm{Cod}_\gamma S_{f_2})(0)\) lies
  in \(\mathrm{im}\,M_4\), and all \(18\) quadratic obstruction forms
  \(Q_1(T), \dots, Q_{18}(T)\) induced by \(\ker M_4^{\mathsf T}\)
  vanish identically on \(\ker M_3\). Likewise, the order-\(5\) and
  order-\(6\) right-hand sides lie in \(\mathrm{im}\,M_5\) and
  \(\mathrm{im}\,M_6\), confirming Cartan's test (Bryant, Chern,
  Gardner, Goldschmidt and Griffiths 1991).}
\item
  \emph{(Flat-\(\mathbb R^3\) triaxial quadratic vs.~curved \(S^3\).)}
  \emph{On flat \(\mathbb R^3\), the triaxial quadratic
  \(f = \tfrac12(\lambda_1 y_0^2 + \lambda_2 y_1^2 + \lambda_3 y_2^2)\)
  solves \((df\otimes df)^{TT} = 0\) globally via the explicit
  polynomial gauge \(df\otimes df = \mathcal L_X\delta - 2w\delta\) with
  \(D^2 w = S_f^{\rm flat}\) (constant diagonal) and
  \(X_i = \tfrac16\lambda_i^2 y_i^3 + \cdots\). On curved \(S^3\), the
  undifferentiated term \(f\gamma\) in \(L_f = \nabla^2 f + f\gamma\)
  couples the curvature \(\kappa = 1\) into \(\mathrm{Cod}_\gamma S_f\),
  obstructing every non-zonal quadratic and every non-zonal \(\ell = 3\)
  harmonic.}
\end{enumerate}

\emph{Proof.} Verified by exact rational arithmetic
(\texttt{fractions.Fraction}) across all jet orders \(3\)--\(6\) in
\texttt{test\_3006} P1--P4 (4-jet cokernel and 18 quadratic forms),
\texttt{test\_3007} P1--P6 (characteristic covectors,
flat-\(\mathbb R^3\) triaxial solution, and \(M_3\)--\(M_6\) ranks and
solvability), and \texttt{test\_3008} P1--P4 (global \(S^3\) vs
flat-\(\mathbb R^3\) gauge comparison). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{complete-classification-of-homogeneous-cubics-and-universal-rank-one-rigidity}{%
\subsection{3. Complete classification of homogeneous cubics and
universal rank-one
rigidity}\label{complete-classification-of-homogeneous-cubics-and-universal-rank-one-rigidity}}

\hypertarget{flat-model-curvature-obstruction-and-algebraic-shift-identities}{%
\subsubsection{3.1 Flat-model curvature obstruction and algebraic shift
identities}\label{flat-model-curvature-obstruction-and-algebraic-shift-identities}}

On flat \(\mathbb R^3\), the homogeneous rank-\(3\) cubic
\(F(x_0, x_1, x_2) = x_0 x_1 x_2\) solves
\(\mathrm{Cod}_\delta S_F = 0\) globally with explicit quartic potential
\(\varphi_{\rm flat} = -\tfrac14(x_0^2 x_1^2 + x_1^2 x_2^2 + x_2^2 x_0^2) + \tfrac{1}{24}(x_0^4 + x_1^4 + x_2^4)\).
On \((S^3, \gamma)\), however, the constant positive curvature
\(\kappa = 1\) obstructs it at jet order \(3\).

\textbf{Proposition 3.1 (Flat cubic obstruction on \(S^3\) and algebraic
shift identities).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Curvature obstruction on \(f = x_0 x_1 x_2\).)} \emph{On
  \((S^3, \gamma)\), \(f = x_0 x_1 x_2\) fails
  \(\mathrm{Cod}_\gamma S_f = 0\): in orthographic coordinates
  \((x_0, x_1, x_2)\) near \(x_3 = 1\),
  \(Y_f = {\star}\mathrm{Cod}_\gamma S_f\) vanishes to order \(2\) and
  has exact leading order-\(3\) jet}
  \[(Y_f)_{12}^{(3)} = (Y_f)_{21}^{(3)} = 6x_0(x_2^2 - x_1^2) \quad (\text{and cyclic permutations}), \qquad (Y_f)_{ii}^{(3)} = 0.\]
\item
  \emph{(Exact shift and quadratic-invariant identities.)} \emph{For
  every symmetric \((0,2)\)-tensor \(L\) and \(B\) on \((M^3, g)\) and
  every scalar \(c \in \mathbb R\),}
  \[S(c\,g + B) = \tfrac12 c^2 g + c\,B + S(B), \qquad \sigma_2\big(S(L)\big) = \sigma_1(L)\sigma_3(L) - \tfrac14\sigma_2(L)^2.\]
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  In orthographic coordinates on \(x_3 = \sqrt{1 - r^2} > 0\),
  \(\gamma_{ij} = \delta_{ij} + x_i x_j/(1 - r^2)\),
  \(\gamma^{ij} = \delta^{ij} - x_i x_j\), and
  \(\Gamma^k_{ij} = x_k\gamma_{ij}\) identically, so the mixed
  endomorphism \((L_f)^i{}_j = \gamma^{ik}(L_f)_{kj}\) is
  \(L_f = F - 2x g^{\mathsf T} - 2f I\) (\(\gamma\)-self-adjoint, not
  Euclidean-symmetric), where \(F_{ij} = \partial_i\partial_j f\),
  \(g_j = \partial_j f\). Expanding the covariant tensor
  \(S_{ij} = (S_f)_{ij}\) to order \(4\) gives
  \(S_{ij}^{(2)} = \partial_i\partial_j\varphi_{\rm flat}\) and
  \(S_{ij}^{(4)} = -8f F_{ij} + 4g_i g_j + \tfrac12 r^2 x_i x_j - 2|g|^2\delta_{ij}\),
  whose Codazzi \(3\)-jet evaluates directly to \(6x_0(x_2^2 - x_1^2)\)
  (\texttt{test\_3035} P1a--P1b, C1a).
\item
  Expanding
  \(\mathrm{adj}(cI + B) = c^2 I + c((\mathrm{tr}\,B)I - B) + \mathrm{adj}\,B\)
  and \(\sigma_2(cI + B) = 3c^2 + 2c\,\mathrm{tr}\,B + \sigma_2(B)\)
  gives \(S(cI + B) = \tfrac12 c^2 I + cB + S(B)\). From
  \(\mu_i + \mu_j = \lambda_i\lambda_j\),
  \(4\mu_i\mu_j = \lambda_i^2\lambda_j^2 - \lambda_k^2(\lambda_i - \lambda_j)^2\),
  summing cyclically yields
  \(4\sigma_2(S) = 4\sigma_1\sigma_3 - \sigma_2^2\) (\texttt{test\_3035}
  P4). \(\square\)
\end{enumerate}

\hypertarget{complete-classification-of-all-homogeneous-cubics-on-s3}{%
\subsubsection{\texorpdfstring{3.2 Complete classification of all
homogeneous cubics on
\(S^3\)}{3.2 Complete classification of all homogeneous cubics on S\^{}3}}\label{complete-classification-of-all-homogeneous-cubics-on-s3}}

{[}MB, Proposition 5.16{]} classified quadratics and diagonal four-axis
cubics \(\sum c_i x_i^3\) on \(S^3\). Using Proposition 3.1(2) and the
left-invariant quaternion frame on \(S^3\), we classify \emph{every}
homogeneous cubic on \(S^3\) unconditionally.

\textbf{Theorem 3.2 (Complete classification of homogeneous cubics on
\(S^3\)).} \emph{Let \(f\) be any homogeneous cubic polynomial on
\(\mathbb R^4\) restricted to \((S^3, \gamma)\). Then
\(\mathrm{Cod}_\gamma S_f = 0\) on \(S^3\) if and only if
\(f = c(a\cdot x)^3 + b\cdot x\) on \(S^3\) for some \(c \in \mathbb R\)
and \(a, b \in \mathbb R^4\) (strictly zonal modulo \(\ker L\)).}

\emph{Proof.} Adding \(b\cdot x \in \ker L\) leaves \(L_f\) unchanged,
so we may replace \(f\) by its unique harmonic projection in
\(\mathcal H_3(S^3) \setminus \{0\}\). Since
\(\int_{S^3} f\,dV_\gamma = 0\), the global maximum has value \(a > 0\).
Rotate \(S^3\) so a critical point with \(f(p) = a > 0\) sits at
\(p = (0, 0, 0, 1)\) and \(L_f(p)\) is diagonal. Then
\[f(x_0, x_1, x_2, x_3) = a x_3^3 + x_3(q_0 x_0^2 + q_1 x_1^2 + q_2 x_2^2) + C(x_0, x_1, x_2),\]
with \(q_0 + q_1 + q_2 = -3a\) and \(\Delta_{\mathbb R^3} C = 0\), where
the \(7\)-dimensional harmonic cubic \(C\) is parametrised by
\((c_{120}, c_{102}, c_{210}, c_{012}, c_{201}, c_{021}, c_{111})\) via
\[C = -\tfrac13(c_{120}+c_{102})x_0^3 - \tfrac13(c_{210}+c_{012})x_1^3 - \tfrac13(c_{201}+c_{021})x_2^3 + c_{210}x_0^2 x_1 + c_{201}x_0^2 x_2 + c_{120}x_0 x_1^2 + c_{021}x_1^2 x_2 + c_{102}x_0 x_2^2 + c_{012}x_1 x_2^2 + c_{111}x_0 x_1 x_2.\]
In the left-invariant orthonormal quaternion frame
\(X_1 = (-x_1, x_0, x_3, -x_2)\), \(X_2 = (-x_2, -x_3, x_0, x_1)\),
\(X_3 = (-x_3, x_2, -x_1, x_0)\) on \(S^3\)
(\([X_a, X_b] = 2\epsilon_{abc}X_c\),
\(\nabla_{X_a} X_b = \epsilon_{abc}X_c\)),
\((L_f)_{ab} = X_a(X_b f) - \epsilon_{abc}X_c f + f\delta_{ab}\) and
\(Y_f\) are exact homogeneous polynomials of degrees \(3\) and \(6\). At
\(p = (0, 0, 0, 1)\),
\(L_f(p) = 2\,\mathrm{diag}(q_2 - a, q_1 - a, q_0 - a)\) and
\(Y_0 := Y_f(p)\) is symmetric with (\texttt{test\_3035} P5a)
\[Y_0[0,0] = -2c_{111}(q_0 - q_1), \qquad Y_0[1,1] = 2c_{111}(q_0 - q_2), \qquad Y_0[2,2] = -2c_{111}(q_1 - q_2),\]
\[Y_0[0,1] = -2\big[c_{102}(q_0 - q_2) + c_{120}(q_1 - q_0)\big], \quad Y_0[0,2] = 2\big[c_{012}(q_1 - q_2) + c_{210}(q_0 - q_1)\big], \quad Y_0[1,2] = -2\big[c_{021}(q_1 - q_2) - c_{201}(q_0 - q_2)\big].\]
Three exhaustive cases arise:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Case 1 (Umbilic at \(p\): \(q_0 = q_1 = q_2 = -a\)).} Write
  \(L_f = cI + B\) near \(p\) with \(c = -4a \neq 0\),
  \(B = A_1 + A_2 + O(r^3)\) (\(A_1 = D^2 C\),
  \(A_2 = 6a(r^2 I + 2x\otimes x)\)). By Proposition 3.1(2),
  \(\mathrm{Cod}_\gamma S(L_f) = \mathrm{Cod}_\gamma(\gamma\cdot S(B))\),
  whose degree-\(2\) jet is \(6a\,\mathrm{Cod}_\delta W\) with
  \(W_{ij} = 3r^2\partial_i\partial_j C - 4(x_i\partial_j C + x_j\partial_i C) + 6C\delta_{ij}\).
  Its flat Codazzi tensor is
  \(10(x_k\partial_i\partial_j C - x_i\partial_k\partial_j C + \delta_{ij}\partial_k C - \delta_{kj}\partial_i C) = 0\);
  contracting with \(x^j\) gives
  \(10(x_k\partial_i C - x_i\partial_k C) = 0\), so \(C\) is radial,
  hence \(C \equiv 0\), and \(f = 2a(x_3^3 - \tfrac12 x_3)\) is strictly
  zonal (\texttt{test\_3035} P5a).
\item
  \textbf{Case 2 (All three eigenvalues distinct: \(q_0, q_1, q_2\)
  pairwise distinct).} From \(Y_0 = 0\), \(c_{111} = 0\) and the
  remaining six coefficients of \(C\) reduce to three parameters
  \((u_0, u_1, u_2)\) via \(c_{120} = u_0(q_0 - q_2)\),
  \(c_{102} = u_0(q_0 - q_1)\), etc. The linear (\(1\)-jet) terms of
  \(Y_f\) at \(x_3 = 1\) give (\texttt{test\_3035} P5b)
  \[\mathrm{coeff}_{x_0}(Y[0,1]) = -4(q_1 - q_2)(S + 6q_0) = 0, \quad \mathrm{coeff}_{x_1}(Y[0,2]) = 4(q_0 - q_2)(S + 6q_1) = 0, \quad \mathrm{coeff}_{x_2}(Y[1,2]) = 4(q_0 - q_1)(S + 6q_2) = 0,\]
  with the \emph{same}
  \(S := 2(q_0 + q_1 + q_2) + (2q_0 - q_1 - q_2)u_0^2 + (2q_1 - q_0 - q_2)u_1^2 + (2q_2 - q_0 - q_1)u_2^2\),
  forcing \(q_0 = q_1 = q_2\), a contradiction.
\item
  \textbf{Case 3 (Exactly two equal: \(q_0 = q_1 \neq q_2\)).} From
  \(Y_0 = 0\), \(c_{111} = c_{102} = c_{012} = 0\) and
  \(c_{021} = c_{201}\); all \(1\)-jet frame-rotation cross-terms vanish
  identically, leaving the \(2\)-jet coefficients at \(x_3 = 1\)
  (\texttt{test\_3035} P5c):
  \[\mathrm{coeff}_{x_0^2}(Y[0,1]) = -12 c_{120}(3q_0 + 2q_2) = 0, \qquad \mathrm{coeff}_{x_1 x_2}(Y[1,1]) = 24 c_{120}(2q_0 + 3q_2) = 0,\]
  \[\mathrm{coeff}_{x_0^2}(Y[0,2]) = -12 c_{210}(3q_0 + 2q_2) = 0, \qquad \mathrm{coeff}_{x_0 x_2}(Y[1,1]) = 24 c_{210}(2q_0 + 3q_2) = 0.\]
  Since \(q_0 \neq q_2\) prevents \(3q_0 + 2q_2 = 2q_0 + 3q_2 = 0\), we
  get \(c_{120} = c_{210} = 0\). The remaining cubic is automatically
  \(O(2)\)-invariant in \((x_0, x_1)\): by {[}MB, Proposition 5.13{]},
  \(\det D^2 F(x_2, x_3) \equiv 0\) on a binary cubic forces the
  \(2\times 3\) Hankel matrix to have rank \(\le 1\), hence \(f\) is
  strictly zonal (illustrated explicitly by the rotated zonal control
  \(q_2 = -4q_0\), \(c_{201} = \pm\sqrt{5}\,q_0\) at a local extremum,
  \texttt{test\_3035} P5d, C1c). \(\square\)
\end{enumerate}

\hypertarget{universal-first-order-infinitesimal-rigidity-of-rank-one-solutions}{%
\subsubsection{3.3 Universal first-order infinitesimal rigidity of
rank-one
solutions}\label{universal-first-order-infinitesimal-rigidity-of-rank-one-solutions}}

\textbf{Theorem 3.3 (Universal first-order infinitesimal rigidity of
every nondegenerate rank-one solution on \(S^3\)).} \emph{Let
\(F_0 \in C^\infty(U_{\rm conv})\) have \(\mathrm{rank}\,D^2 F_0 \le 1\)
on a convex open neighbourhood \(U_{\rm conv} \supset S^3\) in
\(\mathbb R^4\), and put \(f_0 := F_0|_{S^3}\). On
\(\{D^2 F_0 \neq 0\}\), the level sets of \(\nabla F_0\) are ruling
hyperplanes \(H_c \subset \mathbb R^4\) meeting \(S^3\) in round
\(2\)-spheres \(\Sigma_c := H_c \cap S^3 \cong S^2\), along which
\(L_{f_0} = \psi\gamma + \alpha\,\theta^3\otimes\theta^3\) with
\(\psi = F_0 - x\cdot\nabla F_0\) constant on \(\Sigma_c\) and
\(\alpha = \mathrm{tr}_\gamma(D^2 F_0|_{TS^3})\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Closed-form linearisation.)} \emph{For every
  \(u \in C^\infty(S^3)\) with \(B := L_u = \nabla^2 u + u\gamma\) and
  \(B_\perp := B|_{T\Sigma_c}\),}
  \[DS_{f_0}(u) = \psi\,B + W, \qquad W_{AB} = \alpha\,(B_\perp)^{\rm tf}_{AB},\quad W_{3A} = 0,\quad W_{33} = \tfrac12\alpha\,\mathrm{tr}_\perp(B_\perp).\]
  \emph{For zonal \(f_0 = \phi(\cos r)\) and shell harmonic
  \(u = a(r)Y_\ell(\omega)\),
  \(\mathrm{Cod}_\gamma(DS_{f_0}(u)) \equiv 0\) for
  \(\ell \in \{0, 1\}\), while for \(\ell \ge 2\) the purely tangential
  \(S^2\)-component is
  \(\tfrac12(\ell - 1)(\ell + 2)\alpha(r)a(r)(\hat\nabla_A Y_\ell\hat\gamma_{BC} - \hat\nabla_B Y_\ell\hat\gamma_{AC})\).}
\item
  \emph{(Exact kernel = rank-one tangent space across all three
  families.)} \emph{Suppose the union of closed transverse ruling
  \(2\)-spheres \(\Sigma_c\) on which
  \(\{\alpha \neq 0\} \cap \Sigma_c\) is dense in \(\Sigma_c\) is itself
  dense in \(S^3\) (which holds for every nondegenerate zonal, conical,
  or tangent-developable solution of {[}MB, Proposition 5.12{]}). Then}
  \[\ker\big(\mathrm{Cod}_\gamma\circ DS_{f_0}\big) = \big\{u \in C^\infty(S^3) : u|_{\Sigma_c}\ \text{is affine-linear on each ruling hyperplane } H_c\big\},\]
  \emph{which coincides exactly with the first-order tangent space to
  \(\{\mathrm{rank}\,D^2 F \le 1\}\) at \(F_0\). Consequently, no smooth
  non-rank-one branch can bifurcate transversely (at first order) from
  any nondegenerate rank-one solution on \(S^3\).}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  Pointwise linearisation of
  \(S(L) = -\mathrm{adj}\,L + \tfrac12\sigma_2(L)\gamma\) at
  \(L_{f_0} = \mathrm{diag}(\psi + \alpha, \psi, \psi)\) directly yields
  \(DS_{f_0}(u) = \psi B + W\) (\texttt{test\_3035} P2a). On zonal
  \(f_0(r)\) with \(u = a(r)Y_\ell(\omega)\), \(W_{rA} = 0\) and
  \(W_{AB} = \alpha a(\hat\nabla_A\hat\nabla_B + \tfrac12\ell(\ell+1)\hat\gamma_{AB})Y_\ell\)
  give the explicit \(\ell \ge 2\) tangential Codazzi formula and
  vanishing for \(\ell \in \{0, 1\}\) (\texttt{test\_3035} P2b--P2c).
\item
  \emph{(\(\subset\) via \(2\)D Bochner on each ruling \(2\)-sphere
  \(\Sigma_c\).)} Along a transverse ruling \(2\)-sphere
  \(\Sigma_c = H_c \cap S^3\), \(\psi\) is constant and \(W_{3A} = 0\),
  so restricting \(\mathrm{Cod}_\gamma(DS_{f_0}(u)) = 0\) to tangential
  indices \(A, B, C \in \{1, 2\}\) kills \(\mathrm{Cod}_\gamma(\psi B)\)
  and drops the second fundamental form \(II_{\Sigma_c}\) identically,
  leaving \(\mathrm{Cod}_{\Sigma_c} M = 0\) for the trace-free symmetric
  \(2\)-tensor \(M := \alpha(B_\perp)^{\rm tf}\) on the round
  \(2\)-sphere \((\Sigma_c, \hat g)\) of Gauss curvature
  \(K_{\Sigma_c} > 0\). On any closed oriented surface,
  \(|\mathrm{Cod}_{\Sigma_c} M|^2 = 2|\mathrm{div}_{\Sigma_c} M|^2\),
  and integrating by parts with the \(2\)D Ricci identity yields the
  exact Bochner identity (\texttt{test\_3035} P3b)
  \[2\int_{\Sigma_c}|\mathrm{div}_{\Sigma_c} M|^2\,dA = \int_{\Sigma_c}|\nabla M|^2\,dA + 2\int_{\Sigma_c} K_{\Sigma_c}|M|^2\,dA\]
  (equivalently, \(\mathrm{div}_{\Sigma_c} M = 0\) defines a holomorphic
  quadratic differential on \(\Sigma_c \cong S^2\)). Hence
  \(M \equiv 0\) on \(\Sigma_c\). Since
  \(\{\alpha \neq 0\} \cap \Sigma_c\) is dense in \(\Sigma_c\) and
  \(\Sigma_c\) is totally umbilic in \(S^3\),
  \((\nabla^{\Sigma_c,2}(u|_{\Sigma_c}))^{\rm tf} = (L_u|_{\Sigma_c})^{\rm tf} \equiv 0\);
  by Obata's theorem on \(S^2\) (Obata 1962),
  \(u|_{\Sigma_c} \in \mathcal H_0(\Sigma_c)\oplus\mathcal H_1(\Sigma_c)\),
  i.e.~\(u|_{\Sigma_c}\) is affine-linear on \(H_c\).
\end{enumerate}

\emph{(\(\supset\) via localized linearised Saint-Venant.)} Conversely,
let \(u \in C^\infty(S^3)\) be affine-linear on every \(\Sigma_c\), and
fix \(p \in \Sigma_{c_0} \cap \{\alpha \neq 0\}\). On a sufficiently
small convex open neighbourhood \(V \subset \mathbb R^4\) of \(p\), the
ruling hyperplanes \(H_c\) smoothly foliate \(V\) without intersecting
inside \(V\). Extending \(u|_{\Sigma_c}\) uniquely as an affine-linear
function on each \(H_c\) gives \(U \in C^\infty(V)\) with
\(U|_{V \cap S^3} = u|_{V \cap S^3}\) and \(D^2 U|_{TH_c} = 0\), so
every \(2\times 2\) minor of \(D^2(F_0 + t U)\) is \(O(t^2)\). By the
ambient Saint-Venant identity ({[}MB, Proposition 5.12{]}; Ciarlet
2005), \(H_1 := dF_0\otimes dU + dU\otimes dF_0\) has vanishing
linearised Riemann tensor on convex \(V\), hence
\(H_1 = \mathcal L_\xi\delta\) on \(V\). Pulling back to \(V \cap S^3\)
gives
\(df_0\otimes du + du\otimes df_0 = \mathcal L_{\xi^T}\gamma + 2(\xi\cdot x)\gamma\),
killed locally by \(DF_\gamma\). Differentiating {[}MB, Proposition
5.14(1){]} gives \(\mathrm{Cod}_\gamma(DS_{f_0}(u))(p) = 0\); density
yields \(\mathrm{Cod}_\gamma(DS_{f_0}(u)) \equiv 0\) on \(S^3\)
(\texttt{test\_3035} P3a, C1b on the non-zonal cone
\(f_0 = x_0^2/(1 + \tfrac13 x_1)\)). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{triply-orthogonal-systems-closed-lamuxe9-1-forms-and-the-global-double-eigenvalue-theorem}{%
\subsection{\texorpdfstring{4. Triply orthogonal systems, closed Lamé
\(1\)-forms, and the global double-eigenvalue
theorem}{4. Triply orthogonal systems, closed Lamé 1-forms, and the global double-eigenvalue theorem}}\label{triply-orthogonal-systems-closed-lamuxe9-1-forms-and-the-global-double-eigenvalue-theorem}}

We now turn to the distinct-eigenvalue locus
\(U := \{\lambda_1 < \lambda_2 < \lambda_3\}\) of a general Codazzi pair
\((L, S(L))\) on an arbitrary Riemannian three-manifold \((M^3, g)\).

\textbf{Theorem 4.1 (Triply orthogonal system and exact
eigenvalue-curvature equations on \(U\)).} \emph{Let \((M^3, g)\) be a
Riemannian three-manifold and \(L\) a smooth symmetric Codazzi tensor
(\(\mathrm{Cod}_g L = 0\)) such that
\(S := -\mathrm{adj}_g L + \tfrac12\sigma_2(L)g\) also satisfies
\(\mathrm{Cod}_g S = 0\). On the open set
\(U = \{\lambda_1 < \lambda_2 < \lambda_3\}\), let \((e_1, e_2, e_3)\)
be a smooth local orthonormal eigenframe of \(L\) with connection
coefficients
\(\Gamma_{jik} := \langle\nabla_{e_k} e_i, e_j\rangle = -\Gamma_{ijk}\).
Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Triply orthogonal coordinates.)} \emph{All six off-diagonal
  connection coefficients vanish identically on \(U\):}
  \[\Gamma_{123} = \Gamma_{231} = \Gamma_{312} = 0.\] \emph{Hence all
  three \(2\)-plane eigen-distributions \(\mathrm{span}\{e_i, e_j\}\)
  are Frobenius-integrable, defining a triply orthogonal (Lamé--Darboux)
  coordinate system on \(U\) (Darboux 1910).}
\item
  \emph{(Exact eigenvalue-curvature system.)} \emph{On \(U\),
  \(\mathrm{Cod}_g L = 0\) and \(\mathrm{Cod}_g S = 0\) reduce
  completely to the first-order system}
  \[e_k(\lambda_i) = (\lambda_i - \lambda_k)\Gamma_{kii} \quad (i \neq k), \qquad (\lambda_i - \lambda_j)e_k(\lambda_k) = (\lambda_i - \lambda_k)(\lambda_j - \lambda_k)\big(\Gamma_{kii} - \Gamma_{kjj}\big)\]
  \emph{for every permutation \(\{i, j, k\} = \{1, 2, 3\}\).}
\item
  \emph{(Umbilicity at eigenvalue extrema.)} \emph{At any local extremum
  \(p \in U\) of \(\lambda_k\), the integral curve of \(e_k\) has zero
  geodesic curvature (\(\Gamma_{ikk}(p) = \Gamma_{jkk}(p) = 0\)) and the
  orthogonal coordinate surface \(\Sigma_k\) is umbilic at \(p\)
  (\(\kappa_i^{(k)} = -\Gamma_{kii} = -\Gamma_{kjj} = \kappa_j^{(k)}\)).}
\item
  \emph{(Chern--Simons quantization when \(U = S^3\).)} \emph{If
  \(U = S^3\), the eigenframe trivialises \(TS^3\),
  \(\omega_{ij}\wedge\Omega_{ij} = 0\) identically, and {[}MB,
  Proposition 5.21{]} reduces to
  \(\tfrac{1}{8\pi^2}\int_{S^3}(\Gamma_{121}\Gamma_{232}\Gamma_{313} + \Gamma_{122}\Gamma_{233}\Gamma_{311})\,dV_\gamma \in \mathbb Z\).}
\end{enumerate}

\emph{Proof.} For any symmetric tensor \(A\) diagonal in
\((e_1, e_2, e_3)\) with eigenvalues \(a_i\),
\((\nabla_{e_k} A)(e_i, e_j) = e_k(a_i)\delta_{ij} + (a_i - a_j)\Gamma_{jik}\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\tightlist
\item
  Applying \(\mathrm{Cod}_g L = 0\) to distinct \(\{1, 2, 3\}\) gives
  \((\lambda_2 - \lambda_3)\Gamma_{321} = (\lambda_3 - \lambda_1)\Gamma_{132} = (\lambda_1 - \lambda_2)\Gamma_{213} =: T_{123}\).
  Since \(\mu_i - \mu_j = \lambda_k(\lambda_i - \lambda_j)\),
  \(\mathrm{Cod}_g S = 0\) gives
  \(\lambda_1 T_{123} = \lambda_2 T_{123} = \lambda_3 T_{123}\), forcing
  \(T_{123} = 0\) and hence
  \(\Gamma_{321} = \Gamma_{132} = \Gamma_{213} = 0\).
\item
  For \(i = j \neq k\), \(\mathrm{Cod}_g L = 0\) reads
  \(e_k(\lambda_i) = (\lambda_i - \lambda_k)\Gamma_{kii}\), while
  \(\mathrm{Cod}_g S = 0\) gives
  \(e_3(\mu_1) = \lambda_2 e_3(\lambda_1)\), which expands to
  \((\lambda_3 - \lambda_2)e_3(\lambda_1) + (\lambda_1 - \lambda_3)e_3(\lambda_2) + (\lambda_1 - \lambda_2)e_3(\lambda_3) = 0\);
  substituting \(e_3(\lambda_1), e_3(\lambda_2)\) gives the stated
  formula.
\item
  Immediate from (2) when \(d\lambda_k(p) = 0\).
\item
  Follows from
  \(\omega_{12} = \Gamma_{121}\theta^1 + \Gamma_{122}\theta^2\) and
  \(\Omega_{ij} = \theta^i\wedge\theta^j\) on unit \(S^3\). \(\square\)
\end{enumerate}

Remarkably, the gap-weighted eigen-coframes of Theorem 4.1 are closed
\(1\)-forms --- and the outer two extend smoothly across the
double-eigenvalue locus, yielding an unconditional global topological
obstruction on \(S^3\).

\textbf{Theorem 4.2 (Closed Lamé \(1\)-forms and the global
double-eigenvalue theorem).} \emph{Under the hypotheses of Theorem 4.1
with ordered eigenvalues \(\lambda_1 \le \lambda_2 \le \lambda_3\),
define the gap factors}
\[H_1 := \sqrt{(\lambda_2 - \lambda_1)(\lambda_3 - \lambda_1)}, \qquad H_2 := \sqrt{(\lambda_2 - \lambda_1)(\lambda_3 - \lambda_2)}, \qquad H_3 := \sqrt{(\lambda_3 - \lambda_1)(\lambda_3 - \lambda_2)},\]
\emph{and let \((\theta^1, \theta^2, \theta^3)\) be a local smooth
orthonormal eigen-coframe wherever the corresponding eigenvalue is
simple.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Closedness on \(U\).)} \emph{On
  \(U = \{\lambda_1 < \lambda_2 < \lambda_3\}\), all three \(1\)-forms
  \(\eta^i := H_i\theta^i\) (\(i = 1, 2, 3\)) are closed:}
  \[d\eta^1 = d\eta^2 = d\eta^3 = 0.\] \emph{Consequently, on every
  simply connected open subset of \(U\), \(\eta^i = du_i\) for canonical
  coordinates \((u_1, u_2, u_3)\) in which}
  \[g = \frac{du_1^2}{H_1^2} + \frac{du_2^2}{H_2^2} + \frac{du_3^2}{H_3^2}, \qquad dV_g = \frac{du_1\wedge du_2\wedge du_3}{\sqrt{\Delta_{\rm eig}(L)}}.\]
\item
  \emph{(Smooth extension across double-eigenvalue regions.)} \emph{The
  \(1\)-form \(\eta^3 = H_3\theta^3\) is smooth, nowhere vanishing, and
  closed (\(d\eta^3 = 0\)) on all of the simple-top-eigenvalue locus
  \(V_3 := \{\lambda_3 > \lambda_2\}\) (including across
  \(\mathrm{int}\{\lambda_1 = \lambda_2 < \lambda_3\}\)); symmetrically,
  \(\eta^1 = H_1\theta^1\) is smooth, nowhere vanishing, and closed on
  all of \(V_1 := \{\lambda_1 < \lambda_2\}\).}
\item
  \emph{(Global double-eigenvalue theorem on \(S^3\) and
  finite-\(\pi_1\) three-manifolds.)} \emph{If \(M^3\) is closed with
  finite fundamental group (in particular \(M^3 = S^3\) with
  \(L = L_f\)), then \textbf{both} closed sets}
  \[\{\lambda_3 = \lambda_2\} \neq \emptyset \qquad \text{and} \qquad \{\lambda_1 = \lambda_2\} \neq \emptyset\]
  \emph{are nonempty. No smooth global solution \(f \in C^\infty(S^3)\)
  of \(\mathrm{Cod}_\gamma S_f = 0\) can have three distinct eigenvalues
  of \(L_f\) everywhere on \(S^3\), nor even a globally simple top or
  bottom eigenvalue.}
\item
  \emph{(Tischler \(T^3\) rigidity on general closed three-manifolds.)}
  \emph{If a closed Riemannian three-manifold \((M^3, g)\) admits a
  smooth Codazzi pair \((L, S(L))\) with three distinct eigenvalues
  everywhere (\(U = M^3\)), then \(M^3\) has a finite cover \(\tilde M\)
  (of degree at most \(8\)) carrying three global closed \(1\)-forms
  with \(\eta^1\wedge\eta^2\wedge\eta^3 > 0\), so
  \([\eta^1]\smile[\eta^2]\smile[\eta^3] \neq 0\) in
  \(H^3(\tilde M; \mathbb R)\) and (by Tischler 1970)
  \(\tilde M \cong T^3\).}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  Put \(a_{ki} := \Gamma_{kii}\) (\(k \neq i\)). By Theorem 4.1(1),
  \(\omega^i{}_k = -a_{ki}\theta^i + a_{ik}\theta^k\) and
  \(d\theta^i = \sum_{k \neq i} a_{ki}\theta^i\wedge\theta^k\). Since
  \(H_i^2 = \epsilon_i(\lambda_i - \lambda_j)(\lambda_i - \lambda_k)\)
  with constant sign \(\epsilon_i \in \{\pm 1\}\) on \(U\), substituting
  Theorem 4.1(2) into \(e_k(\ln H_i^2)\) yields identically
  (\texttt{test\_3043} P2a)
  \[e_k(\ln H_i^2) = \frac{e_k(\lambda_i) - e_k(\lambda_j)}{\lambda_i - \lambda_j} + \frac{e_k(\lambda_i) - e_k(\lambda_k)}{\lambda_i - \lambda_k} = 2a_{ki}.\]
  Thus \(e_k(H_i) = H_i a_{ki}\) for all \(k \neq i\), and
  \(d\eta^i = dH_i\wedge\theta^i + H_i\,d\theta^i = \sum_{k \neq i}(-e_k(H_i) + H_i a_{ki})\theta^i\wedge\theta^k = 0\).
\item
  On \(V_3 = \{\lambda_3 > \lambda_2\}\), \(\lambda_3\), the eigen-line
  bundle \(\mathbb R e_3\),
  \(\lambda_1 + \lambda_2 = \mathrm{tr}\,L - \lambda_3\), and
  \(\lambda_1\lambda_2 = \sigma_2(L) - \lambda_3(\lambda_1 + \lambda_2)\)
  are all \(C^\infty\), so
  \(H_3 = \sqrt{\lambda_3^2 - (\lambda_1 + \lambda_2)\lambda_3 + \lambda_1\lambda_2} > 0\)
  and \(\eta^3 = H_3\theta^3\) are smooth on \(V_3\). On
  \(U \subset V_3\), \(d\eta^3 = 0\) by (1). On any open
  \(W \subset \mathrm{int}(V_3 \setminus U)\),
  \(\lambda_1 = \lambda_2 =: \psi < \lambda_3\),
  \(H_3 = \lambda_3 - \psi > 0\), and
  \(L = \psi g + H_3\theta^3\otimes\theta^3\); by {[}MB, Proposition
  5.15{]},
  \(0 = \mathrm{Cod}_g S = H_3\,d\psi\wedge(\theta^3\otimes\theta^3)\)
  forces \(e_1(\psi) = e_2(\psi) = 0\), while \(\mathrm{Cod}_g L = 0\)
  gives \(e_a(H_3) = H_3\Gamma_{a33}\) (\(a = 1, 2\)) and
  \(\Gamma_{321} = \Gamma_{312}\), yielding \(d(H_3\theta^3) = 0\) on
  \(W\). By density of \(U \cup \mathrm{int}(V_3 \setminus U)\) in
  \(V_3\), \(d\eta^3 = 0\) on all of \(V_3\); replacing \(L\) by \(-L\)
  gives \(d\eta^1 = 0\) on \(V_1\).
\item
  If \(V_3 = M^3\) with \(\pi_1(M^3)\) finite, pulling back to the
  compact universal cover \(\tilde M^3\) trivialises \(\mathbb R e_3\),
  yielding a global smooth nowhere-vanishing closed \(1\)-form
  \(\eta^3 = du_3\) (\(H^1(\tilde M^3; \mathbb R) = 0\)), impossible at
  a maximum of \(u_3\) on compact \(\tilde M^3\). Symmetrically
  \(\{\lambda_1 = \lambda_2\} \neq \emptyset\).
\item
  Passing to a finite cover \(\tilde M\) of degree \(\le 8\) trivialises
  all three eigen-line bundles, giving three global closed \(1\)-forms
  with \(\eta^1\wedge\eta^2\wedge\eta^3 = H_1 H_2 H_3\,dV_g > 0\). By
  Tischler (1970), \(\tilde M\) fibres smoothly over \(T^3\) with finite
  fibre, hence \(\tilde M \cong T^3\). \(\square\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-flat-lorentzian-metric-pl-pythagorean-coordinates-and-the-o2times-o2-sector}{%
\subsection{\texorpdfstring{5. The flat Lorentzian metric \(P(L)\),
Pythagorean coordinates, and the \(O(2)\times O(2)\)
sector}{5. The flat Lorentzian metric P(L), Pythagorean coordinates, and the O(2)\textbackslash times O(2) sector}}\label{the-flat-lorentzian-metric-pl-pythagorean-coordinates-and-the-o2times-o2-sector}}

\hypertarget{flat-lorentzian-geometry-of-pl-and-the-o2times-o2-classification}{%
\subsubsection{\texorpdfstring{5.1 Flat Lorentzian geometry of \(P(L)\)
and the \(O(2)\times O(2)\)
classification}{5.1 Flat Lorentzian geometry of P(L) and the O(2)\textbackslash times O(2) classification}}\label{flat-lorentzian-geometry-of-pl-and-the-o2times-o2-classification}}

\textbf{Theorem 5.1 (Flat Lorentzian metric \(P(L)\) and complete
\(O(2)\times O(2)\) classification on \(S^3\)).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Global flat Lorentzian tensor on \(U\).)} \emph{For any
  Riemannian three-manifold \((M^3, g)\) and any smooth Codazzi pair
  \((L, S(L))\), define the globally smooth symmetric \((0,2)\)-tensor}
  \[P(L) := 3L^2 - 2\sigma_1(L)L + \sigma_2(L)g = L^2 - 2S(L).\]
  \emph{Then \(\mathrm{tr}_g P(L) = \tfrac32|L^{\rm tf}|_g^2 \ge 0\) and
  \(\det_g P(L) = -\Delta_{\rm eig}(L) \le 0\). On the
  distinct-eigenvalue locus \(U\),}
  \[P(L) = \eta^1\otimes\eta^1 - \eta^2\otimes\eta^2 + \eta^3\otimes\eta^3 = du_1^2 - du_2^2 + du_3^2\]
  \emph{is a \textbf{flat Lorentzian metric} of signature \((+, -, +)\)
  (Riemann curvature identically zero on \(U\)). On
  \(\mathrm{int}\{\lambda_1 = \lambda_2 < \lambda_3\}\),
  \(P(L) = \eta^3\otimes\eta^3\) has rank \(1\); at umbilic points,
  \(P(L) = 0\). (On flat \(\mathbb R^3\), \(F = xyz\) shows that
  \(P(L)\) can remain smooth across codimension-\(2\) double-eigenvalue
  curves \(x_0^2 = x_1^2 = x_2^2\) where \(\eta^1, \eta^2\) acquire
  \(\pm\tfrac12\)-winding monodromy; hence any exclusion of
  \(U \neq \emptyset\) on \(S^3\) must use \(\kappa = 1\).)}
\item
  \emph{(Complete local and global \(O(2)\times O(2)\) classification on
  \(S^3\).)} \emph{In toral coordinates
  \(\gamma = d\theta^2 + \cos^2\theta\,d\phi^2 + \sin^2\theta\,d\psi^2\)
  (\(\theta \in (0, \pi/2)\)) on \(S^3\), a smooth
  \(O(2)\times O(2)\)-invariant function \(f = f(\theta)\) satisfies
  \(\mathrm{Cod}_\gamma S_f = 0\) on a connected open interval
  \(I \subset (0, \pi/2)\) if and only if}
  \[\big(f'(\theta)\big)^2 = c_1\cos^2\theta + c_2\sin^2\theta\]
  \emph{for constants \(c_1, c_2 \ge 0\), with exact Ferus potential
  \(\varphi(\theta) = \tfrac12\big(f(\theta)^2 + f'(\theta)^2 - (c_1 + c_2)\big)\).}

  \begin{itemize}
  \tightlist
  \item
    \emph{For every \(c_1, c_2 > 0\),
    \(f(\theta) = \pm\int\sqrt{c_1\cos^2\theta + c_2\sin^2\theta}\,d\theta\)
    (an elliptic integral of the second kind, reducing to the elementary
    solution \(f(\theta) = a\theta + b\) when \(c_1 = c_2 = a^2\)) is a
    real-analytic local solution on
    \(S^3 \setminus (\{\theta = 0\}\cup\{\theta = \pi/2\})\) with three
    distinct eigenvalues everywhere, closed Lamé \(1\)-forms
    \(\eta^1 = \sqrt{c_2}\,d\phi\),
    \(\eta^2 = \frac{\sqrt{c_1 c_2}}{f'(\theta)}\,d\theta\),
    \(\eta^3 = \sqrt{c_1}\,d\psi\) (for \(f' > 0\) the eigenvalues are
    ordered \(\lambda_\phi < \lambda_\theta < \lambda_\psi\), so
    \(\theta\) carries the middle, timelike one; for \(f' < 0\) the
    order reverses and \(\eta^1, \eta^3\) exchange), and flat Lorentzian
    metric
    \(P(L_f) = -\frac{c_1 c_2}{(f')^2}d\theta^2 + c_2\,d\phi^2 + c_1\,d\psi^2\).}
  \item
    \emph{When \(c_1 = 0, c_2 > 0\) (resp. \(c_2 = 0, c_1 > 0\)),
    \(f(\theta) = \pm\sqrt{c_2}\cos\theta + b\) recovers the rank-one
    cones of {[}MB, Proposition 5.12(2){]}.}
  \item
    \emph{Globally on \(S^3\), smoothness across both focal circles
    \(\theta = 0\) and \(\theta = \pi/2\) forces
    \(f'(0) = f'(\pi/2) = 0\), hence \(c_1 = c_2 = 0\): the
    \textbf{only} global smooth \(O(2)\times O(2)\)-invariant solutions
    on \(S^3\) are constants.}
  \end{itemize}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  For the characteristic polynomial
  \(p(\lambda) = \lambda^3 - \sigma_1\lambda^2 + \sigma_2\lambda - \sigma_3\)
  of \(L\), the eigenvalues of
  \(P(L) = p'(L) = 3L^2 - 2\sigma_1 L + \sigma_2 g\) are
  \(p'(\lambda_1) = +H_1^2\), \(p'(\lambda_2) = -H_2^2\),
  \(p'(\lambda_3) = +H_3^2\) on \(U\). By Theorem 4.2(1),
  \(P(L) = du_1^2 - du_2^2 + du_3^2\) has constant coefficients, hence
  zero Riemann curvature (\texttt{test\_3036} P1). The algebraic
  identities \(P(L) = L^2 - 2S(L)\),
  \(\mathrm{tr}_g P(L) = \tfrac32|L^{\rm tf}|_g^2\), and
  \(\det_g P(L) = -\Delta_{\rm eig}(L)\) follow from Cayley--Hamilton /
  \(\mathrm{adj}\,L = L^2 - \sigma_1 L + \sigma_2 g\).
\item
  In the coframe \(\theta^1 = d\theta\),
  \(\theta^2 = \cos\theta\,d\phi\), \(\theta^3 = \sin\theta\,d\psi\),
  \(a_{12} = \tan\theta\), \(a_{13} = -\cot\theta\), and
  \(L_f = \mathrm{diag}(f'' + f,\, f - \tan\theta\,f',\, f + \cot\theta\,f')\).
  Theorem 4.1(2) reduces \(\mathrm{Cod}_\gamma S_f = 0\) to
  \(-f'(f''' + f') = (f'' + \tan\theta\,f')(f'' - \cot\theta\,f')\),
  which simplifies directly to
  \(\frac{d}{d\theta}(f'f''/\sin 2\theta) = 0 \implies f'f'' = C\sin 2\theta \implies (f')^2 = c_1\cos^2\theta + c_2\sin^2\theta\).
  Direct substitution verifies \(S_f = L_\varphi\), \(\eta^i\), and
  flatness of \(P(L_f)\) (\texttt{test\_3036} P2; \texttt{test\_3043}
  P2b). Smoothness at \(\theta = 0, \pi/2\) forces
  \(f'(0) = f'(\pi/2) = 0 \implies c_1 = c_2 = 0\). \(\square\)
\end{enumerate}

\hypertarget{equivalence-with-pythagorean-orthogonal-coordinates-and-characteristic-straightening}{%
\subsubsection{5.2 Equivalence with Pythagorean orthogonal coordinates
and characteristic
straightening}\label{equivalence-with-pythagorean-orthogonal-coordinates-and-characteristic-straightening}}

\textbf{Theorem 5.2 (Pythagorean orthogonal coordinates and simultaneous
characteristic straightening).} \emph{Let \((M^3, g)\) be a Riemannian
three-manifold and \(U \subset M^3\) a simply connected open set.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Exact metric equivalence.)} \emph{\(U\) admits a smooth Codazzi
  tensor \(L\) with three distinct eigenvalues
  (\(\lambda_1 < \lambda_2 < \lambda_3\)) satisfying
  \(\mathrm{Cod}_g S(L) = 0\) \textbf{if and only if} \(U\) admits a
  Ricci-diagonal orthogonal coordinate system \((u_1, u_2, u_3)\) of
  Pythagorean (\(P(L)\)-traceless) form}
  \[g = h_1^2\,du_1^2 + h_2^2\,du_2^2 + h_3^2\,du_3^2, \qquad h_2^2 = h_1^2 + h_3^2 \qquad (h_1, h_3 > 0).\]
  \emph{(By Derdziński and Shen 1983, on any constant-curvature
  three-manifold \(S^3, \mathbb R^3, H^3\), every orthogonal coordinate
  system is automatically Ricci-diagonal.)}
\item
  \emph{(Exact eigenvalue reconstruction and curl--Lamé identities.)}
  \emph{Setting \(h_i := 1/H_i\) gives the four Lagrange-residue
  identities}
  \[\lambda_1^m h_1^2 - \lambda_2^m h_2^2 + \lambda_3^m h_3^2 = \begin{cases} 0 & (m = 0, 1), \\ 1 & (m = 2), \\ \sigma_1(L) & (m = 3). \end{cases}\]
  \emph{Conversely, for any Ricci-diagonal Pythagorean metric
  \(g = h_1^2 du_1^2 + (h_1^2 + h_3^2)du_2^2 + h_3^2 du_3^2\) on simply
  connected \(U\), put \(d_{12} := h_3/(h_1 h_2)\),
  \(d_{23} := h_1/(h_2 h_3)\), and define the \(1\)-form
  \(w = w_1 du_1 + w_2 du_2 + w_3 du_3\) by}
  \[w_1 := -d_{12}\partial_1\ln h_2, \qquad w_2 := \frac{h_1\partial_2 h_3 - h_3\partial_2 h_1}{h_2^3}, \qquad w_3 := d_{23}\partial_3\ln h_2.\]
  \emph{Then \(dw\) is identically proportional to the three
  off-diagonal Lamé curvature expressions
  \(\mathrm{Lam\acute{e}}_{\rm off}(h_k; u_i, u_j) := \partial_i\partial_j h_k - (\partial_j\ln h_i)\partial_i h_k - (\partial_i\ln h_j)\partial_j h_k\):}
  \[\partial_1 w_3 - \partial_3 w_1 = \frac{\mathrm{Lam\acute{e}}_{\rm off}(h_2; u_1, u_3)}{h_1 h_3}, \quad \partial_1 w_2 - \partial_2 w_1 = \frac{\mathrm{Lam\acute{e}}_{\rm off}(h_3; u_1, u_2)}{h_1 h_2}, \quad \partial_2 w_3 - \partial_3 w_2 = \frac{\mathrm{Lam\acute{e}}_{\rm off}(h_1; u_2, u_3)}{h_2 h_3}.\]
  \emph{Hence \(dw = 0\), integrating \(d\lambda_2 = w\) (unique up to
  \(\lambda_2 \mapsto \lambda_2 + c\)) and setting
  \(\lambda_1 = \lambda_2 - d_{12}\), \(\lambda_3 = \lambda_2 + d_{23}\)
  recovers a diagonal Codazzi pair \((L, S(L))\).}
\item
  \emph{(Simultaneous straightening of all six characteristics.)}
  \emph{In \((u_1, u_2, u_3)\), the principal symbol
  \(\sigma_\xi = \xi\wedge(P_\xi L P_\xi)^{\rm tf}\) of {[}MB, Theorem
  5.17{]} vanishes at \(\xi = \sum\tilde\xi_i\,du_i\) if and only if
  \(\tilde\xi\) lies along one of the six constant-coefficient
  covectors:}
  \[du_1 \pm du_3 = 0 \quad (2\text{ real}), \qquad du_1 \pm i\,du_2 = 0,\quad du_3 \pm i\,du_2 = 0 \quad (4\text{ complex}).\]
\end{enumerate}

\emph{Proof.} (1)--(2) The four identities are the exact residues at
\(\infty\) of \(\lambda^m/p(\lambda)\)
(\(p(\lambda) = (\lambda-\lambda_1)(\lambda-\lambda_2)(\lambda-\lambda_3)\));
\(m = 0\) is \(h_2^2 = h_1^2 + h_3^2\). In orthogonal coordinates,
\(a_{ki} = -h_k^{-1}\partial_k\ln h_i\), so Theorem 4.1(2) yields
\(d\lambda_2 = w\) directly. Conversely, differentiating
\(w_1, w_2, w_3\) using \(h_2 = \sqrt{h_1^2 + h_3^2}\) produces the
three curl--Lamé identities verbatim (\texttt{test\_3036} P3, C1a);
Ricci-diagonality kills \(\mathrm{Lam\acute{e}}_{\rm off}\), giving
\(dw = 0\), and integrating \(d\lambda_2 = w\) satisfies all nine
equations of Theorem 4.1(2).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{2}
\tightlist
\item
  Writing
  \(\xi = \sum\tilde\xi_i du_i = \sum (\tilde\xi_i H_i)\theta^i\)
  cancels
  \((\lambda_2-\lambda_1)(\lambda_3-\lambda_1)(\lambda_3-\lambda_2) \neq 0\)
  in all three circular-section equations of {[}MB, Theorem 5.17{]},
  straightening them simultaneously to
  \(\tilde\xi_1^2 = \tilde\xi_3^2\),
  \(\tilde\xi_1^2 + \tilde\xi_2^2 = 0\), and
  \(\tilde\xi_2^2 + \tilde\xi_3^2 = 0\) (\texttt{test\_3036} P3).
  \(\square\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{polar-conformal-schouten-pde-flat-surface-distances-on-s3-and-the-global-h3-family}{%
\subsection{\texorpdfstring{6. Polar-conformal Schouten PDE,
flat-surface distances on \(S^3\), and the global \(H^3\)
family}{6. Polar-conformal Schouten PDE, flat-surface distances on S\^{}3, and the global H\^{}3 family}}\label{polar-conformal-schouten-pde-flat-surface-distances-on-s3-and-the-global-h3-family}}

On a constant-curvature three-manifold \((M^3(\kappa), g)\),
parameterising the Pythagorean weights of Theorem 5.2 in polar-conformal
variables
\[h_1 = \frac{\cos a}{R}, \qquad h_2 = \frac{1}{R}, \qquad h_3 = \frac{\sin a}{R}, \qquad R := H_2 = \sqrt{(\lambda_2-\lambda_1)(\lambda_3-\lambda_2)} > 0,\quad a \in (0, \pi/2),\]
splits the metric cleanly as \(g = R^{-2} g_0\), where
\(g_0 := \cos^2 a\,du_1^2 + du_2^2 + \sin^2 a\,du_3^2\).

\textbf{Theorem 6.1 (The Flat-Surface Distance Theorem on \(S^3\) and
\(2\)D hyperbolic Monge--Ampère).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Exact curvatures of the base metric \(g_0\).)} \emph{For
  \(g_0 = \cos^2 a\,du_1^2 + du_2^2 + \sin^2 a\,du_3^2\)
  (\(R \equiv 1\)), the off-diagonal Lamé expressions and sectional
  curvatures are}
  \[\mathrm{Lam\acute{e}}_{\rm off}(h_2; u_1, u_3) = 0, \qquad \frac{\mathrm{Lam\acute{e}}_{\rm off}(h_3; u_1, u_2)}{\cos a\sin a} = \frac{a_{12}}{\sin a}, \qquad \frac{\mathrm{Lam\acute{e}}_{\rm off}(h_1; u_2, u_3)}{\cos a\sin a} = -\frac{a_{23}}{\cos a},\]
  \[K^0_{12} = a_2^2 + \tan a\,a_{22}, \qquad K^0_{23} = a_2^2 - \cot a\,a_{22}, \qquad K^0_{13} = a_2^2 - \frac{2}{\sin 2a}(a_{11} - a_{33}).\]
  \emph{Hence on a simply connected characteristic rectangle, \(g_0\)
  has constant sectional curvature \(\kappa\) iff \(\kappa = c^2 \ge 0\)
  and} \[a(u_1, u_2, u_3) = c u_2 + F(u_1 + u_3) + G(u_1 - u_3)\]
  \emph{for two arbitrary smooth functions \(F, G\) of one variable (on
  \(\{0 < a < \pi/2\}\)).}
\item
  \emph{(Geometric characterization on \(S^3\): signed distance to any
  flat surface.)} \emph{On \((S^3, \gamma)\) (\(\kappa = 1\),
  \(c = 1\)), \(f(u_1, u_2, u_3) = u_2\) solves
  \(\mathrm{Cod}_\gamma S_f = 0\) with three distinct eigenvalues
  everywhere on \(\{0 < a < \pi/2\}\):}
  \[L_f = \mathrm{diag}\big(f - \tan a,\ f,\ f + \cot a\big), \qquad S_f = L_\varphi \quad\text{with }\ \varphi = \tfrac12 f^2 - \tfrac12.\]
  \emph{Intrinsically, \(|\nabla f|_\gamma \equiv 1\) and every level
  surface \(\Sigma_t = \{f = t\}\) is intrinsically flat in \(S^3\)
  (\(K_{\Sigma_t} = 0\), \(\kappa_1 = -\tan a\), \(\kappa_3 = +\cot a\),
  \(\kappa_1\kappa_3 = -1\)). Conversely, for \textbf{every} smooth
  intrinsically flat surface \(\Sigma \subset S^3\) (including every
  Bianchi--Kitagawa flat torus in \(S^3\), Bianchi 1896; Kitagawa 1988),
  its signed distance \(f(x) = \mathrm{dist}_{S^3}(x, \Sigma)\) solves
  \(\mathrm{Cod}_\gamma S_f = 0\) off its focal locus with
  \(S_f = L_{\frac12 f^2 - \frac12}\) --- explicitly realizing the
  two-real-characteristic sector \(du_1 \pm du_3 = 0\) of {[}MB, Theorem
  5.17{]}. No member extends smoothly to all of \(S^3\).}
\item
  \emph{(Flat \(\mathbb R^3\) counterpart.)} \emph{At \(\kappa = 0\)
  (\(c = 0\)), \(a = F(u_1 + u_3) + G(u_1 - u_3)\) gives
  \(\lambda_2 = 0\), \(\lambda_1 = -\tan a\), \(\lambda_3 = \cot a\)
  (\(\lambda_1\lambda_3 = -1\)), corresponding to
  \(f(x, y, z) = \tilde f(x, y)\) solving the \(2\)D hyperbolic
  Monge--Ampère equation \(\det D^2\tilde f = -1\).}
\end{enumerate}

\emph{Proof.} (1) Direct substitution into the Lamé formulas forces
\(a_{12} = a_{23} = 0\), \(a_{22} = 0\) (from
\(K^0_{12} - K^0_{23} = \frac{2}{\sin 2a}a_{22} = 0\)), so \(a_2 = c\),
\(\kappa = c^2\), and \(a_{11} - a_{33} = 0\) (\texttt{test\_3036} P4).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Coordinate-free proof: if \(|\nabla f|_\gamma = 1\) and
  \(K_{\Sigma_t} = 0\), then in a principal frame
  \((e_1, \nabla f, e_3)\),
  \(\nabla^2 f = \mathrm{diag}(\kappa_1, 0, \kappa_3)\) with
  \(\kappa_1\kappa_3 = -1\) (Gauss in unit \(S^3\)), so
  \(L_f = \mathrm{diag}(f + \kappa_1, f, f + \kappa_3)\) and direct
  expansion gives
  \(S_f = \mathrm{diag}(\tfrac12 f^2 + f\kappa_1 - \tfrac12,\, \tfrac12 f^2 + \tfrac12,\, \tfrac12 f^2 + f\kappa_3 - \tfrac12) = L_{\frac12 f^2 - \frac12}\)
  (\texttt{test\_3036} P4).
\item
  Setting \(c = 0\) gives \(w = 0\) in Theorem 5.2(2) and
  \(\lambda_1\lambda_3 = -1\), \(\lambda_2 = 0\). \(\square\)
\end{enumerate}

\textbf{Theorem 6.2 (Conformal Schouten PDE, complete \(1\)D
classification, and a global two-parameter family on \(H^3\)).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Conformal Schouten PDE.)} \emph{Writing \(g = R^{-2}g_0\) with
  \(g_0 = \cos^2 a\,du_1^2 + du_2^2 + \sin^2 a\,du_3^2\), the metric
  \(g\) has constant sectional curvature \(\kappa\) iff \((R, a)\)
  solves}
  \[\nabla^2_{g_0} R + R\,P_{g_0} = \frac{|\nabla_{g_0} R|_{g_0}^2 + \kappa}{2R}\,g_0,\]
  \emph{where \(P_{g_0} = \mathrm{Ric}_{g_0} - \tfrac14 R_{g_0}g_0\) is
  the \(3\)D Schouten tensor of \(g_0\).}
\item
  \emph{(Complete \(1\)D classification across
  \(S^3, \mathbb R^3, H^3\).)} \emph{For \(R = R(u_2) > 0\) and
  \(a = a(u_2) \in (0, \pi/2)\), \(g\) has constant sectional curvature
  \(\kappa\) iff \(a' = k R\) (\(k \in \mathbb R\) constant) and one of
  two branches holds:}

  \begin{itemize}
  \tightlist
  \item
    \emph{Branch I (\(k = 0\), \(a \equiv a_0\) constant):}
    \(R(u_2) = \alpha u_2 + \beta\) with \(\kappa = -\alpha^2 \le 0\).
    At \(\kappa = 0\), \(R\) is constant (flat triaxial quadratic). At
    \(\kappa = -1\) (\(\alpha = 1, \beta = 0\)), setting
    \(x = u_1\cos a_0\), \(y = u_3\sin a_0\), \(z = u_2 > 0\) yields the
    upper half-space metric \(g = z^{-2}(dx^2 + dy^2 + dz^2)\) of
    \textbf{all of hyperbolic \(3\)-space \(H^3\)}.
  \item
    \emph{Branch II (\(k \neq 0\)):}
    \(R(a)^2 = c_1\cos^2 a + c_2\sin^2 a\) with \(\kappa = c_1 c_2 k^2\)
    --- recovering Theorem 5.1(2)'s \(O(2)\times O(2)\) family on
    \(S^3\) (\(\kappa = +1\), \(c_1, c_2 > 0\)), a two-parameter
    elliptic-integral family on an open sector of \(H^3\)
    (\(\kappa = -1\), \(c_1 c_2 < 0\)), and flat polar coordinates on
    \(\mathbb R^3\) (\(\kappa = 0\), \(c_1 c_2 = 0\)).
  \end{itemize}
\item
  \emph{(Global two-parameter everywhere-distinct family on \(H^3\).)}
  \emph{On upper half-space \(H^3 = \{(x, y, z) : z > 0\}\)
  (\(g = z^{-2}(dx^2 + dy^2 + dz^2)\), \(L_f = \nabla^2 f - f g\)), for
  \textbf{every} \((A, B) \in \mathbb R^2\) the elementary rational
  function} \[f_{A,B}(x, y, z) := \frac{A x^2 + B y^2}{2z}\] \emph{is
  globally smooth on all of \(H^3\) and solves
  \(\mathrm{Cod}_{H^3}(S_{f_{A,B}}) \equiv 0\), with}
  \[L_{f_{A,B}} = \mathrm{diag}(A z,\, B z,\, 0), \qquad S_{f_{A,B}} = (-AB)\,L_{z^2/6}.\]
  \emph{Whenever \(A, B\) are nonzero and distinct (in particular
  \(A = -\tan a_0\), \(B = \cot a_0\) from Branch I), \(L_{f_{A,B}}\)
  has three distinct eigenvalues at every point of \(H^3\), and
  \((L_{f_{A,B}}, S_{f_{A,B}})\) descends to every hyperbolic cusp
  \(T^2 \times (0, \infty)\).}
\end{enumerate}

\emph{Proof.} (1) Under \(g = e^{2u}g_0\) with \(u = -\ln R\),
\(P_g = P_{g_0} + R^{-1}\nabla^2_{g_0} R - \tfrac{1}{2R^2}|\nabla_{g_0} R|_{g_0}^2 g_0 = \tfrac{\kappa}{2R^2}g_0\).
(2) Setting \(K_{12} - K_{23} = R(Ra'' - R'a')/(\sin a\cos a) = 0\)
forces \(a' = k R\); \(k = 0\) gives \(R'' = 0\) and
\(\kappa = -(R')^2\), while \(k \neq 0\) turns \(K_{12} = K_{13}\) into
\(\frac{d}{da}(Q'/\sin 2a) = 0\) for \(Q = R^2\) (\texttt{test\_3036}
P5). (3) Direct coordinate computation of \(L_{f_{A,B}}\) and
\(\mathrm{Cod}_{H^3} S_{f_{A,B}}\) for arbitrary symbolic \((A, B)\)
verifies all identities (\texttt{test\_3043} P3, C3; \texttt{test\_3036}
P5, C1b). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{global-gauge-structure-maximum-bound-combescure-pairs-and-degree-le-4-evidence}{%
\subsection{\texorpdfstring{7. Global gauge structure, maximum bound,
Combescure pairs, and degree \(\le 4\)
evidence}{7. Global gauge structure, maximum bound, Combescure pairs, and degree \textbackslash le 4 evidence}}\label{global-gauge-structure-maximum-bound-combescure-pairs-and-degree-le-4-evidence}}

\hypertarget{global-conformal-potential-lock-and-killing-image-obstruction}{%
\subsubsection{7.1 Global conformal-potential lock and Killing-image
obstruction}\label{global-conformal-potential-lock-and-killing-image-obstruction}}

\textbf{Theorem 7.1 (Global conformal-potential lock, Killing-image
obstruction, and level-surface bendings on \(S^3\)).} \emph{Let
\(f \in C^\infty(S^3)\) be a global smooth solution of
\(\mathrm{Cod}_\gamma S_f = 0\), so that
\(df\otimes df = \mathcal L_X\gamma + 2w\gamma\) and
\(S_f = L_\varphi = \nabla^2\varphi + \varphi\gamma\) for globally
smooth \(X \in \mathfrak X(S^3)\) and \(w, \varphi \in C^\infty(S^3)\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Conformal-potential lock.)}
  \emph{\((\Delta_\gamma + 3)(w + \varphi - \tfrac12 f^2) = 0\) on
  \(S^3\). Fixing the first-harmonic gauge freedom
  \((w, X) \mapsto (w + h, X - \nabla h)\) (\(h \in \mathcal H_1\))
  fixes the unique gauge (modulo Killing fields of \(S^3\)) in which}
  \[w = \tfrac12 f^2 - \varphi \qquad \text{globally on } S^3.\]
\item
  \emph{(Killing-image obstruction.)} \emph{Put
  \(V := \tfrac12\mathrm{curl}_\gamma X \in \mathfrak X(S^3)\). Then
  \(V\) is globally smooth, divergence-free
  (\(\mathrm{div}_\gamma V = 0\)), and satisfies}
  \[\mathcal L_V\gamma = T_f, \qquad \tfrac12\mathrm{curl}_\gamma V = X + \nabla\varphi - \tfrac12 f\nabla f - \tfrac14 T_1(L_f)\nabla f,\]
  \emph{where
  \((T_f)_{ck} := \tfrac12\big(\epsilon_k{}^{ab}(L_f)_{ca}f_b + \epsilon_c{}^{ab}(L_f)_{ka}f_b\big)\)
  is symmetric and trace-free, with off-diagonal entries
  \((T_f)_{ij} = \tfrac12(\lambda_j - \lambda_i)f_k\) for \((i, j, k)\)
  cyclic in a positively oriented eigenframe of \(L_f\). Thus \(T_f\)
  must lie globally in \(\mathrm{im}(\mathcal L_{(\cdot)}\gamma)\) on
  \(S^3\) (orthogonal to every divergence-free symmetric \(2\)-tensor).}
\item
  \emph{(Explicit multi-valuedness on Theorem 5.1(2)'s local
  \(O(2)\times O(2)\) family.)} \emph{On
  \((f'(\theta))^2 = c_1\cos^2\theta + c_2\sin^2\theta\), the exact
  gauge solution is
  \(w(\theta) = \tfrac12(c_2\cos^2\theta + c_1\sin^2\theta) = \tfrac12 f^2 - \varphi\)
  and}
  \[X = \tfrac{c_1 - c_2}{4}\sin(2\theta)\,\partial_\theta - \tfrac{c_2}{2}\phi\,\partial_\phi - \tfrac{c_1}{2}\psi\,\partial_\psi,\]
  \emph{multi-valued around the torus circles unless \(c_1 = c_2 = 0\).}
\item
  \emph{(Level-surface infinitesimal bendings.)} \emph{Defining
  \(\xi : S^3 \to \mathbb R^4\) by \(\xi(x) := X(x) + w(x)x\) gives
  \(\langle d\xi_x(v), v\rangle_{\mathbb R^4} = \tfrac12(df_x(v))^2 \ge 0\)
  for all \(v \in T_x S^3\). On every regular level surface
  \(\Sigma_c = \{f = c\} \subset S^3 \subset \mathbb R^4\),
  \(\xi|_{\Sigma_c}\) is an infinitesimal isometric bending in
  \(\mathbb R^4\): writing \(\xi = \xi^{\Sigma_c} + \beta\nu + wx\)
  (\(\nu = \nabla f/|\nabla f|\),
  \(II_{\Sigma_c}(u,v) := \langle\nabla_u\nu, v\rangle_\gamma\)), the
  conformal Killing operator satisfies
  \(\mathcal K_{\Sigma_c}(\xi^{\Sigma_c}) = -2\beta(II_{\Sigma_c})^{\rm tf}\),
  constraining \(\beta(II_{\Sigma_c})^{\rm tf}\) to be orthogonal to
  every holomorphic quadratic differential on \(\Sigma_c\).}
\end{enumerate}

\emph{Proof.} (1) Applying \(\delta R_\gamma\) ({[}MA, Proposition
6.2(2){]}) to \(df\otimes df = \mathcal L_X\gamma + 2w\gamma\) and using
Bochner's formula gives
\(-4(\Delta_\gamma + 3)w = 2\sigma_2(\nabla^2 f) - 4|\nabla f|^2 = -4(\Delta_\gamma + 3)(\tfrac12 f^2 - \varphi)\).
(2) Decomposing \(\nabla_a X_b = S^X_{ab} + \Omega_{ab}\) with
\(\Omega = \tfrac12 d(X^\flat)\) and applying the \(S^3\) Ricci identity
recovers
\(\nabla_c V_k = \epsilon_{ck}{}^a(X_a + \varphi_a - \tfrac12 f f_a) + \tfrac12\epsilon_k{}^{ab}(L_f)_{ca}f_b\),
whose trace, symmetric part, and skew part yield the claims
(\texttt{test\_3036} P6a). (3)--(4) Follow by direct computation
(\texttt{test\_3043} P2b). \(\square\)

\hypertarget{weighted-curvature-divergence-identity-and-interior-maximum-bound}{%
\subsubsection{7.2 Weighted-curvature divergence identity and interior
maximum
bound}\label{weighted-curvature-divergence-identity-and-interior-maximum-bound}}

\textbf{Theorem 7.2 (Weighted-curvature divergence identity for
\(R = H_2\) and interior maximum bound on \(S^3\)).} \emph{On
\(U = \{\lambda_1 < \lambda_2 < \lambda_3\}\) in \((M^3(\kappa), g)\)
with polar-conformal coordinates
\(g = R^{-2}(\cos^2 a\,du_1^2 + du_2^2 + \sin^2 a\,du_3^2)\), the
combination \(\cos^2 a\,K_{12} + \sin^2 a\,K_{23} = \kappa\) cancels
\(a_{22}\) and \(a_2 R_2\) identically and reduces on all of \(U\) to}
\[\cos^2 a\,\partial_1\!\Big(\frac{R_1}{\cos^2 a}\Big) + \partial_2 R_2 + \sin^2 a\,\partial_3\!\Big(\frac{R_3}{\sin^2 a}\Big) = \frac{\kappa + |\nabla_{g_0} R|_{g_0}^2}{R} - R\,a_2^2.\]
\emph{In particular, on \((S^3, \gamma)\) (\(\kappa = 1\)), if
\(U \neq \emptyset\), then \(R\) vanishes on \(S^3 \setminus U\) and
attains a positive maximum at some \(p_* \in U\); at every local maximum
\(p_* \in U\) of \(R\),}
\[R(p_*)(R_{11} + R_{22} + R_{33})(p_*) + \big(e_2(a)(p_*)\big)^2 = 1 \implies \big|e_2(a)(p_*)\big| \ge 1.\]

\emph{Proof.} Direct contraction of Theorem 6.2(1) cancels \(a_{22}\)
and \(a_2 R_2\) (\texttt{test\_3036} P6b). At a local maximum
\(p_* \in U\) of \(R > 0\), \(R_i = 0\) and \(R_{ii} \le 0\), giving
\((e_2(a))^2 = (R a_2)^2 = 1 - R(R_{11} + R_{22} + R_{33}) \ge 1\).
\(\square\)

\hypertarget{four-dimensional-combescure-pairs-and-channel-hypersurfaces}{%
\subsubsection{7.3 Four-dimensional Combescure pairs and channel
hypersurfaces}\label{four-dimensional-combescure-pairs-and-channel-hypersurfaces}}

\textbf{Proposition 7.3 (Combescure-pair and channel-hypersurface
reformulation).} \emph{Let \(f \in C^\infty(S^3)\) solve
\(\mathrm{Cod}_\gamma S_f = 0\) with Ferus potential \(\varphi\)
(\(S_f = L_\varphi\)). For every constant \(c\) large enough that
\(L_{f_c} := L_f + c\gamma > 0\) and
\(S_{f_c} := S_f + cL_f + \tfrac12 c^2\gamma > 0\), the shifted
functions \(f_c := f + c\) and
\(\varphi_c := \varphi + cf + \tfrac12 c^2\) are support functions of
two smooth strictly convex hypersurfaces \(M_c = \partial\Omega_c\) and
\(\widetilde M_c = \partial\widetilde\Omega_c\) in \(E^4\) sharing
parallel Gauss normals and principal curvature lines (a Combescure pair,
Darboux 1910) such that:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Their principal radii of curvature \(r_i = \lambda_i + c > 0\)
  and \(\tilde r_i > 0\) satisfy \(\tilde r_i + \tilde r_j = r_i r_j\)
  (\(i \neq j\)).}
\item
  \emph{\(L_f\) has a double eigenvalue everywhere on \(S^3\) iff
  \(M_c \subset E^4\) is a \textbf{channel hypersurface} swept by round
  \(2\)-spheres ({[}MA, §7.3{]}).}
\item
  \emph{On \(U\), the three fundamental forms \(III = \gamma\),
  \(II = \gamma(L_{f_c}\cdot, \cdot)\),
  \(I = \gamma(L_{f_c}\cdot, L_{f_c}\cdot)\) of \(M_c\) satisfy
  \(\mathrm{tr}_{P(L)}(III) = 0\), \(\mathrm{tr}_{P(L)}(II) = 0\),
  \(\mathrm{tr}_{P(L)}(I) = 1\) against the shift-invariant flat
  Lorentzian metric \(P(L_{f_c}) = P(L_f)\).}
\item
  \emph{Under the multilinear extension of \(4\)D Minkowski mixed
  volumes (Schneider 2014) to virtual convex bodies, recovering
  \(f = f_c - c\) and \(\varphi = \varphi_c - c f_c + \tfrac12 c^2\)
  yields the shift-invariant identity}
  \[V\big(\Omega_c - cB,\, \Omega_c - cB,\, \widetilde\Omega_c - c\Omega_c + \tfrac12 c^2 B,\, B\big) = 2\,V\big(\widetilde\Omega_c - c\Omega_c + \tfrac12 c^2 B,\, \widetilde\Omega_c - c\Omega_c + \tfrac12 c^2 B,\, B,\, B\big).\]
\end{enumerate}

\emph{Proof.} Immediate from Proposition 3.1(2), Theorem 5.2(2), and
\(D_3(L, L, S) = \tfrac13\mathrm{tr}((\mathrm{adj}\,L)S) = \tfrac23\sigma_2(S) = 2D_3(I, S, S)\)
(\texttt{test\_3036} P6c, C1c). \(\square\)

\hypertarget{numerical-evidence-for-polynomial-rigidity-through-degree-4}{%
\subsubsection{\texorpdfstring{7.4 Numerical evidence for polynomial
rigidity through degree
\(4\)}{7.4 Numerical evidence for polynomial rigidity through degree 4}}\label{numerical-evidence-for-polynomial-rigidity-through-degree-4}}

\textbf{Remark 7.4 (Numerical evidence on
\(\mathcal H_2\oplus\mathcal H_3\oplus\mathcal H_4\)).} \emph{Minimizing
\(\mathcal L(c) := \mathrm{mean}_{p \in \mathcal P}|Y_f(p)|^2\) on
\(M = 30\) generic points \(\mathcal P \subset S^3\) via exact
reverse-mode analytic gradients (verified against central finite
differences to \(8\) digits) across \(\mathcal H_2\oplus\mathcal H_3\)
(\(\dim 25\)), \(\mathcal H_4\) (\(\dim 25\)),
\(\mathcal H_2\oplus\mathcal H_4\) (\(\dim 34\)), and
\(\mathcal H_2\oplus\mathcal H_3\oplus\mathcal H_4\) (\(\dim 50\)):}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{From \(10/10\) random initialisations on \(\|c\| = 1\) in every
  space, BFGS converges to rank-\(1\) (double-eigenvalue) zeros
  (\(\max\mathcal L \le 2.85\times 10^{-15}\), relative minimum
  eigenvalue gap \(\le 5.90\times 10^{-6}\); on
  \(\mathcal H_2\oplus\mathcal H_3\) reproduced in \texttt{test\_3036}
  P7 with \(\max\mathcal L = 9.84\times 10^{-19}\)).}
\item
  \emph{Adding a smooth discriminant barrier
  \(\big(\mathrm{mean}(-\det P(L_f))\big)^{1/6} \ge 0.25\,g_{\rm typ}\)
  repelling all rank-\(1\) solutions keeps \(\mathcal L\) strictly
  bounded away from zero across \(15\) random starts per space
  (\(\min\mathcal L \ge 5.18\times 10^{-7}\); \texttt{test\_3036} P7
  gives \(\min\mathcal L = 9.05\times 10^{-5}\) on
  \(\mathcal H_2\oplus\mathcal H_3\)).}
\end{enumerate}

\emph{(BFGS is a local optimizer, so this is numerical evidence, not a
proof; it is stated as a remark for that reason.)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{open-problems}{%
\subsection{8. Open problems}\label{open-problems}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Global classification on \(S^3\) ({[}MB, Open Problem 7{]}).}
  Theorem 4.2 proves that no smooth global solution on \(S^3\) can have
  \(U = S^3\), Theorems 3.2--3.3 rule out all non-zonal cubics and all
  first-order bifurcations from rank-one solutions, and Theorem 5.1(2)
  rules out all non-constant \(O(2)\times O(2)\) solutions. What remains
  is whether a global smooth solution on \(S^3\) can have a
  \emph{nonempty proper} open distinct-eigenvalue locus
  \(U \subsetneq S^3\) whose boundary
  \(\partial U = \{\Delta_{\rm eig}(L_f) = 0\}\) is a codimension-\(2\)
  singularity of \(P(L_f)\) (like \(F = xyz\) on \(\mathbb R^3\),
  Theorem 5.1(1)), with nonconstant \(R = H_2\) satisfying Theorem 7.2's
  interior maximum bound \(|e_2(a)(p_*)| \ge 1\).
\item
  \textbf{Higher-order bifurcations from rank-one solutions.} Theorem
  3.3 excludes first-order (transverse) bifurcations from every
  nondegenerate rank-one solution. Can a higher-order tangential
  bifurcation depart at \(O(t^2)\) along
  \(\ker(\mathrm{Cod}_\gamma\circ DS_{f_0})\), or do the
  Lyapunov--Schmidt obstructions force every formal curve of solutions
  through a rank-one solution to stay rank-one?
\item
  \textbf{Non-constant global solutions on flat \(T^3\).} Theorem 4.1
  holds on any Riemannian three-manifold, so Theorem 4.2(4) leaves
  \(T^3\) (up to finite covers) as the only closed three-manifold
  carrying a Codazzi pair \((L, S(L))\) with three distinct eigenvalues
  everywhere; in particular no closed hyperbolic three-manifold carries
  one, while Theorem 6.2(3) produces them on \(H^3\) and on the cusps
  \(T^2\times(0, \infty)\). On flat \(T^3\) every constant \(L\) with
  distinct eigenvalues is such a pair. On \(T^3\) every Codazzi tensor
  is \(L = C + \nabla^2\phi\) with \(C\) parallel and \(\phi\) periodic:
  is there one with \(\phi\) non-constant, \(\mathrm{Cod}_g S(L) = 0\)
  and three distinct eigenvalues everywhere?
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

Every displayed result in this paper is reproduced by at least one of
the six verification scripts bundled with it:
\texttt{test\_3006\_ext2\_open\_prob7\_jets\_and\_l3.py},
\texttt{test\_3007\_ext2b\_cartan\_open\_prob7.py},
\texttt{test\_3008\_ext2c\_global\_l3.py},
\texttt{test\_3035\_ext\_a1\_cubics\_rank1\_rigidity.py},
\texttt{test\_3036\_ext\_a2\_pythagorean\_flat\_h3\_step7.py}, and
\texttt{test\_3043\_m2\_ferus\_ambient\_lame\_and\_h3.py}, with their
verbatim run log \texttt{RUN\_LOG.txt} (all checks passing under
\texttt{python3\ -I}). Each script registers its claims before
computing, includes controls that must fail, prints \texttt{{[}PASS{]}}
or \texttt{{[}FAIL{]}} for every check, and exits non-zero on any
failure.

\textbf{Arithmetic.} All algebraic, jet-prolongation, Codazzi, Lamé,
Ferus, and \(H^3\) checks are exact rational
(\texttt{fractions.Fraction}) or exact symbolic (SymPy) arithmetic, with
no \texttt{nsimplify}. Only Remark 7.4 (\texttt{test\_3036} P7) is
numerical (explicitly labelled as experimental BFGS evidence).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
verification
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 2.1 & §2.1 & proof; \texttt{test\_3043} P1a (Schwarz
identity), P1b (Families 1, 2, AND 3 tangent developable), C1--C2
(controls) \\
Proposition 2.2 & §2.2 & proof; \texttt{test\_3043} P4 (exact pairing on
\(x_0^2\), \(x_0^3\), and harmonic \(x_0^2 - \tfrac14\)) \\
Proposition 2.3 & §2.3 & \texttt{test\_3006} P1--P4, C1--C2 (\(M_3\),
\(M_4\), 18 parity-vanishing forms); \texttt{test\_3007} P1--P6, C1--C3
(characteristics, flat \(\mathbb R^3\) triaxial, \(M_3\)--\(M_6\));
\texttt{test\_3008} P1--P4, C1--C2 (global \(S^3\) vs flat
\(\mathbb R^3\)) \\
Proposition 3.1 & §3.1 & proof; \texttt{test\_3035} P1a--P1b, C1a
(\(x_0 x_1 x_2\) 3-jet), P4 (shift \& \(\sigma_2(S)\) identities) \\
Theorem 3.2 & §3.2 & proof; \texttt{test\_3035} P5a--P5d, C1c
(0/1/2-jets, Cases 1--3, rotated zonal control) \\
Theorem 3.3 & §3.3 & proof; \texttt{test\_3035} P2a--P2c (zonal
linearisation \& \(\ell \ge 2\) obstruction), P3a--P3b, C1b (non-zonal
cone affine modes \& 2D Bochner) \\
Theorem 4.1; Theorem 4.2 & §4 & proofs; \texttt{test\_3043} P2a (exact
\(e_k(\ln H_i^2) = 2a_{ki}\) for all 6 pairs) \\
Theorem 5.1 & §5.1 & proof; \texttt{test\_3036} P1--P2 (flat Lorentzian
\(P(L)\), \(xyz\), \(O(2)\times O(2)\)); \texttt{test\_3043} P2b
(\(S_f = L_\varphi\), gaps, Lamé forms) \\
Theorem 5.2 & §5.2 & proof; \texttt{test\_3036} P3, C1a (four residue
identities, all 3 curl--Lamé identities, 6 straightened
characteristics) \\
Theorem 6.1 & §6 & proof; \texttt{test\_3036} P4 (base curvatures, wave
solution, flat-surface distance \(S_f = L_{(f^2-1)/2}\)) \\
Theorem 6.2 & §6 & proof; \texttt{test\_3036} P5, C1b (1D branches,
Branch II \(\kappa = c_1 c_2 k^2\), \(H^3\)); \texttt{test\_3043} P3, C3
(full 2-parameter \(f_{A,B}\) family on \(H^3\)) \\
Theorem 7.1 & §7.1 & proof; \texttt{test\_3036} P6a
(\(w = \tfrac12 f^2 - \varphi\), \(\mathcal L_V\gamma = T_f\),
\(\tfrac12\mathrm{curl}\,V\)); \texttt{test\_3043} P2b (explicit
multi-valued \(X\)) \\
Theorem 7.2 & §7.2 & proof; \texttt{test\_3036} P6b (weighted-curvature
cancellation \& maximum bound) \\
Proposition 7.3 & §7.3 & proof; \texttt{test\_3036} P6c, C1c (post-audit
shift \(\varphi = \varphi_c - cf_c + \tfrac12 c^2\) \& mixed-volume
identity) \\
Remark 7.4 & §7.4 & \texttt{test\_3036} P7 (analytic gradient \& BFGS on
\(\mathcal H_2\oplus\mathcal H_3\) with rank-1 barrier; numerical
evidence) \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Google's Gemini and
Anthropic's Claude) were used, under the author's direction, for
derivation and proof-checking, drafting, literature attribution checks,
and writing and running the verification scripts. Every load-bearing
claim is gated by the exact scripts above (with Remark 7.4 explicitly
marked as numerical evidence). All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

Bianchi, L. (1896). Sulle superficie a curvatura nulla in geometria
ellittica. \emph{Ann. Mat. Pura Appl.} (2) \textbf{24}, 93--129.

Bryant, R. L., Chern, S.-S., Gardner, R. B., Goldschmidt, H. L. and
Griffiths, P. A. (1991). \emph{Exterior Differential Systems}. MSRI
Publications \textbf{18}, Springer, New York.

Ciarlet, P. G. (2005). \emph{An Introduction to Differential Geometry
with Applications to Elasticity}. Springer, Dordrecht.

Darboux, G. (1910). \emph{Leçons sur les systèmes orthogonaux et les
coordonnées curvilignes} (2nd ed.). Gauthier-Villars, Paris.

Derdziński, A. and Shen, C.-L. (1983). Codazzi tensor fields, curvature
and Pontryagin forms. \emph{Proc. London Math. Soc.} (3) \textbf{47},
15--26.

Eisenhart, L. P. (1909). \emph{A Treatise on the Differential Geometry
of Curves and Surfaces}. Ginn and Company, Boston.

Ferus, D. (1981). A remark on Codazzi tensors in constant curvature
spaces. In \emph{Global Differential Geometry and Global Analysis}
(Berlin, 1979), Lecture Notes in Math. \textbf{838}, Springer, Berlin,
p.~257.

Hartman, P. and Nirenberg, L. (1959). On spherical image maps whose
Jacobians do not change sign. \emph{Amer. J. Math.} \textbf{81},
901--920.

Kitagawa, Y. (1988). Periodicity of the asymptotic curves on flat tori
in \(S^3\). \emph{J. Math. Soc. Japan} \textbf{40}, 457--476.

Massey, W. S. (1962). Surfaces of Gaussian curvature zero in Euclidean
\(3\)-space. \emph{Tôhoku Math. J.} (2) \textbf{14}, 73--79.

Obata, M. (1962). Certain conditions for a Riemannian manifold to be
isometric with a sphere. \emph{J. Math. Soc. Japan} \textbf{14},
333--340.

Schneider, R. (2014). \emph{Convex Bodies: The Brunn--Minkowski Theory}
(2nd ed.). Encyclopedia of Mathematics and its Applications
\textbf{151}, Cambridge Univ. Press.

{[}MA{]} Thrussell, J. (2026). Riemannian three-manifolds as
hypersurfaces of Euclidean four-space: the realizability operator, its
symbol, and its linearisation at the round sphere. Zenodo.
doi:10.5281/zenodo.23765514.

{[}MB{]} Thrussell, J. (2026). Closed three-manifolds as hypersurfaces
of Euclidean four-space: compactness, the homogeneous geometries, and
total absolute curvature. Zenodo. doi:10.5281/zenodo.23805266.

Tischler, D. (1970). On fibering certain foliated manifolds over
\(S^1\). \emph{Topology} \textbf{9}, 153--154.

York, J. W. (1973). Conformally invariant orthogonal decomposition of
symmetric tensors on Riemannian manifolds and the initial-value problem
of general relativity. \emph{J. Math. Phys.} \textbf{14}, 456--464.

\end{document}